\documentclass[11pt,letterpaper]{article}

\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage[letterpaper,margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit}
\usepackage{xurl}
\usepackage{hyperref}

\definecolor{primary}{RGB}{24,58,108}
\definecolor{accent}{RGB}{44,104,158}
\definecolor{warmaccent}{RGB}{122,72,24}
\definecolor{calloutbg}{RGB}{241,245,251}
\definecolor{originbg}{RGB}{252,248,240}
\definecolor{noteboxbg}{RGB}{248,249,250}
\definecolor{bordergray}{RGB}{200,210,224}

\hypersetup{
  colorlinks=true,
  linkcolor=primary,
  citecolor=primary,
  urlcolor=primary,
  pdftitle={Uniform Unconditional L[1/3] Discrete Logarithms in Finite Fields of Odd Characteristic},
  pdfauthor={Anonymous}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fd}{\mathfrak{d}}
\newcommand{\ff}{\mathfrak{f}}
\newcommand{\fl}{\mathfrak{l}}
\newcommand{\fm}{\mathfrak{M}}
\newcommand{\fq}{\mathfrak{q}}
\newcommand{\fr}{\mathfrak{r}}
\newcommand{\fA}{\mathfrak{A}}
\newcommand{\fB}{\mathfrak{B}}
\newcommand{\fC}{\mathfrak{C}}
\newcommand{\fD}{\mathfrak{D}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\norm}[1]{\|#1\|}

\newcommand{\intuition}[2]{%
  \vspace{5pt}\noindent\colorbox{calloutbg}{%
    \parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
      \vspace{4pt}\textbf{\color{primary}#1.}\hspace{0.5em}#2\vspace{4pt}%
    }%
  }\vspace{5pt}%
}

\newcommand{\origin}[2]{%
  \vspace{5pt}\noindent\colorbox{originbg}{%
    \parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
      \vspace{4pt}\textbf{\color{warmaccent}#1.}\hspace{0.5em}#2\vspace{4pt}%
    }%
  }\vspace{5pt}%
}

\newcommand{\takeaway}[2]{%
  \vspace{5pt}\noindent\colorbox{noteboxbg}{%
    \parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
      \vspace{4pt}\textbf{\color{accent}#1:}\hspace{0.5em}#2\vspace{4pt}%
    }%
  }\vspace{5pt}%
}

\title{\bfseries\Large Uniform Unconditional $L_Q[1/3]$ Discrete Logarithms\\ in Finite Fields of Odd Characteristic}
\author{Anonymous}
\date{December 17, 2026}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
We present a uniform Las Vegas multitape algorithm for the discrete logarithm problem in the multiplicative group $\F_Q^\times$ of every finite field of odd prime characteristic, where $Q = p^n$ is specified by an odd prime $p$ and a monic irreducible polynomial $f \in \F_p[X]$ of degree $n \ge 1$. Given arbitrary nonzero $g, h \in \F_Q^\times$ with no primitive element, integer factorization, or number-field advice, the algorithm returns the exact order $\ord(g)$ together with the least nonnegative integer $a$ such that $g^a = h$, or certifies that $h \notin \langle g \rangle$ while still returning $\ord(g)$. Including all preprocessing, the expected bit-time over the algorithm's random coins satisfies
\[
  \ln \E T_{\mathrm{bit}} = O\bigl((\ln Q)^{1/3}(\ln\ln Q)^{2/3}\bigr)
\]
uniformly over all odd primes $p$ and all extension degrees $n \ge 1$. In particular, whenever $1 \le n = o((\ln p/\ln\ln p)^2)$, the expected bit-time is $p^{o(1)}$.

The proof is unconditional with respect to the Generalized Riemann Hypothesis, smoothness heuristics, full-rank relation-matrix heuristics, and averaging over characteristics. Our primary proof invokes three recent external results as black boxes: Hu's fixed-width zero-free half-plane for all unitary Hecke characters~\cite{Hu2026}, Cogentic's zero-error $L[1/3]$ integer factorization algorithm~\cite{Cogentic2026}, and deterministic $(pn)^{O(1)}$ fixed-odd-characteristic discrete logarithm algorithms~\cite{OddDlog2026,LZR2026}. In two self-contained appendices, we establish complementary results with reduced or zero recent-preprint dependencies: Appendix~\ref{app:smooth-only} decouples $L_Q[1/3]$ entirely from general $L[1/3]$ integer factorization, and Appendix~\ref{app:classical-subfields} proves a purely classical subfield-torus bound ($p^{E(\alpha)+o(1)}$ and $\exp((\sqrt{2}+o(1))\sqrt{\varphi(n)\ln p\,\ln(\varphi(n)\ln p)})$) relying exclusively on pre-2026 published literature. To keep the multi-scale argument transparent to human readers, we pair the formal proof with a guided exposition of how each conceptual obstacle arose and why natural shortcuts fail. Implied constants in the exponent are large; this is a purely theoretical complexity result with no practical attack, no claim of determinism or polynomial space, and no end-to-end Lean formalization yet.

\smallskip\noindent\textit{AI Provenance Summary.} The underlying mathematical derivations were primarily developed with GPT-6.3 Astra; following the unexpected deactivation of the author's OpenAI account near the end of the research phase, v1 assembly was prepared with Gemini 4 Neon, and v2 mathematical auditing, exposition expansion, and the complete appendix proofs were prepared with Gemini 4 Carbon (in Google Antigravity). No Anthropic products were used. See Section~\ref{sec:provenance} for details.
\end{abstract}

\tableofcontents

\section{Overview, Conceptual Origins, and Reader's Guide}\label{sec:intro}

\subsection{The Problem and Why Uniform \texorpdfstring{$L_Q[1/3]$}{L\_Q[1/3]} Matters}

The \emph{discrete logarithm problem} (DLP) in a finite field $\F_Q$ ($Q = p^n$) asks: given nonzero elements $g, h \in \F_Q^\times$, decide whether $h$ lies in the cyclic subgroup $\langle g \rangle$, and if so, find the least integer $a \ge 0$ such that $g^a = h$. While computing $g^a$ takes polynomial time by repeated squaring, inverting exponentiation in $\F_Q^\times$ has been one of the central testbeds of algorithmic number theory for half a century.

Historically, the provable complexity landscape of finite-field DLP has been fractured across incompatible regimes and separated from heuristic practice by a wide methodological gulf:
\begin{itemize}
  \item \textbf{Fixed characteristic} (small $p$, growing $n$): Quasi-polynomial algorithms~\cite{KleinjungW2022} and sub-quasi-polynomial Las Vegas bounds~\cite{CogenticDLP2026} were recently overtaken by deterministic polynomial-time algorithms running in $(pn)^{O(1)}$ bit-operations in characteristic two~\cite{ZhangChar2} and in every fixed odd characteristic~\cite{OddDlog2026,LZR2026}. Geometrically, these algorithms exploit the Frobenius endomorphism $x \mapsto x^p$ as a low-degree algebraic map. Once $p$ grows super-polynomially in $n$, however, Frobenius has degree $p$, so $(pn)^{O(1)}$ becomes exponential in $\ln p$.
  \item \textbf{Prime fields} ($n = 1$, large $p$): The Number Field Sieve (NFS)~\cite{Gordon1993} achieves \emph{heuristic} expected time $L_p[1/3, c] = \exp((c+o(1))(\ln p)^{1/3}(\ln\ln p)^{2/3})$, where one lifts field elements to algebraic integers in two number fields and hopes their norms factor into small primes as often as random integers of the same size. Turning NFS into an \emph{unconditional} theorem has long faced three notorious barriers: (i) polynomials of bounded degree take values far sparser than all integers, defeating classical smooth-number theorems; (ii) even when smooth relations exist, deterministic algebraic dependencies could cause the relation matrix to drop rank; and (iii) eliminating an arbitrary target requires descending through a tree of intermediate large primes without losing independence across branches. Recently, unconditional deterministic polynomial-space algorithms achieved $2^{O(b/\sqrt{\log b})}$ and $L_Q[1/2, 2\sqrt{6}]$ via lattice Gaussian sums~\cite{Sulmone2026,ZhangGauss2026}, while unconditional Las Vegas prime-field descent reached $L_p[2/5, c]$~\cite{DL25}.
  \item \textbf{Medium-to-large extensions} ($p$ and $n$ growing together): Whenever $1 \ll n \ll (\ln p)^2$, neither world works out of the box. Frobenius has degree $p$ (too large for fixed-characteristic polynomial interpolation), while naive extensions of prime-field descent fix every polynomial coefficient modulo $p$ to force an evaluation identity in $\F_{p^n}$. Fixing coefficients modulo $p$ forces the sampling box to have side length at least $p$, inflating resultant norms so severely that the method hits a hard wall at $n \le (\ln p)^{3/2-\epsilon}$ and leaves the entire regime $(\ln p)^{3/2} \lesssim n \ll (\ln p / \ln\ln p)^2$ without a $p^{o(1)}$ bound.
\end{itemize}

The main result of this paper bridges these worlds with a single uniform, zero-error (Las Vegas) algorithm across every odd prime $p$ and every extension degree $n \ge 1$.

\begin{theorem}[Main Theorem]\label{thm:main}
There exists a uniform Las Vegas multitape Turing machine that, given an odd prime $p$, a monic irreducible polynomial $f \in \F_p[X]$ of degree $n \ge 1$ representing $\F_Q = \F_p[X]/(f)$, and arbitrary nonzero elements $g, h \in \F_Q^\times$ (with no primitive element, no factorization of $Q-1$, and no number-field advice), always returns the exact order $\ord(g)$ together with either the least integer $a \ge 0$ satisfying $g^a = h$ or a certificate that $h \notin \langle g \rangle$. Including all preprocessing, for every valid input the expected bit-time over the algorithm's random coins satisfies
\begin{equation}\label{eq:main-bound}
  \ln \E T_{\mathrm{bit}} = O\bigl((\ln Q)^{1/3}(\ln\ln Q)^{2/3}\bigr), \qquad Q = p^n.
\end{equation}
In particular, throughout the entire degree regime
\begin{equation}\label{eq:subpower-regime}
  1 \le n = o\bigl((\ln p / \ln\ln p)^2\bigr),
\end{equation}
the expected bit-time is sub-polynomial in the characteristic: $\E T_{\mathrm{bit}} = p^{o(1)}$.
\end{theorem}

\takeaway{What This Paper Does and Does Not Claim}{%
Theorem~\ref{thm:main} is a purely asymptotic complexity theorem: the implied constant in~\eqref{eq:main-bound} is deliberately large (on the order of $10^{36}$ in our explicit parameter choices so that every analytic inequality holds with transparent, effortless margins), and the algorithm is neither practical, deterministic, nor polynomial-space (its space complexity is likewise $L_Q[1/3, O(1)]$). It assumes no GRH, no smoothness heuristics, no relation-matrix full-rank heuristics, and no averaging over $p$. Our primary proof (Sections~\ref{sec:lattice}--\ref{sec:dovetailing}) invokes: (1) Hu's theorem~\cite[Theorem~1.2]{Hu2026} giving a zero-free half-plane $\Re s > 7/8$ for all continuous unitary Hecke characters; (2) Cogentic's zero-error $L[1/3]$ integer factorization algorithm~\cite[Theorem~1.1]{Cogentic2026}; (3) the deterministic $(pn)^{O(1)}$ odd-characteristic algorithm~\cite{OddDlog2026,LZR2026}; and (4) classical lattice and algebraic number theory tools (HKZ reduction~\cite{HS2007}, HNF/SNF~\cite{KB1979}). Appendix~\ref{app:smooth-only} removes black-box~(2), and Appendix~\ref{app:classical-subfields} gives a purely classical $L[1/2, \sqrt{2}]$ subfield-torus theorem using no 2026 preprints at all.}

\subsection{How This Proof Was Found: Five Walls and the Ideas That Broke Them}

A formal complexity proof often reads like a finished watch: every gear meshes, every exponent cancels to the tenth decimal place, yet a human reader is left wondering, \emph{``How on earth would anyone think of choosing $\kappa_i = \min(1, |V_0(\theta_i)|/r_i^{1+\deg V_0})$, quotienting out the $\gcd$ of $\lceil 31k/32\rceil$ HKZ vectors, or convolving $l-1$ tiny triangles with one flat-topped trapezoid?''} In truth, none of these devices was invented for ornament. Each was forced by a specific mathematical failure of the most natural preceding attempt. Understanding those failures is the gentlest and fastest way to hold the entire proof in one's head at once.

Let us first sketch the outer shell of the algorithm, which is refreshingly simple. Fix a full-degree element $\alpha \in \F_Q$ ($\F_p(\alpha) = \F_Q$). We sample \emph{one} pair of high-degree monic irreducible integer polynomials $F_1, F_2 \in \Z[X]$ of degree $d \asymp \max(n, (x/\ln x)^{1/3})$ such that $F_1(\alpha) = F_2(\alpha) = 0$ in $\F_Q$. They define two global number fields $K_1 = \Q[\beta_1]$ and $K_2 = \Q[\beta_2]$ equipped with natural reduction maps $\iota_j : \Z[\beta_j] \to \F_Q$ sending $\beta_j \mapsto \alpha$.

To find $\log_b w$ (relative to a base $b \in \F_Q^\times$, for $w \in \{g, h\}$), we do \emph{not} build a factor-base matrix and pray it has full rank. Instead, we generate $r = 2d(1 + B_*) + 1$ independent randomized targets
\[
  y_i = b^{a_i} w^{c_i} \in \F_Q^\times \qquad (1 \le i \le r),
\]
handing \emph{only} the group element $y_i$ to a descent subroutine while keeping $(a_i, c_i)$ secret. For each $y_i$, the descent subroutine produces a pair $(z_{i,1}, z_{i,2}) \in K_1^\times \times K_2^\times$ whose finite prime-ideal valuations are supported entirely on rational primes $\le B_* \approx e^H$, and whose reductions multiply back to $\iota_1(z_{i,1})\iota_2(z_{i,2}) = y_i$. Because $r$ strictly exceeds the total number of prime ideals above primes $\le B_*$ plus all archimedean embeddings of $K_1$ and $K_2$ combined ($2d(1+B_*) < r$), the $r$ valuation-and-logarithm vectors \emph{must} have a nontrivial primitive integer linear dependency $v \in \Z^r$ ($\gcd_i v_i = 1$). By Kronecker's theorem, zero finite valuations and zero archimedean log-moduli force $\prod_{i=1}^r z_{i,j}^{v_i}$ to be a root of unity in $K_j$! Raising that single relation to the $(2d^2)!$ power kills every possible root of unity in a degree-$d$ field, and mapping back to $\F_Q^\times$ via $\iota_1, \iota_2$ hands us
\[
  (2d^2)!\Bigl(\sum_{i=1}^r v_i a_i + (\log_b w)\sum_{i=1}^r v_i c_i\Bigr) \equiv 0 \pmod{Q-1}.
\]
Because the descent procedure never saw the secret tags $c_i$---and crucially, because we \emph{never} filter rows by how long they took---the vector $(c_1, \dots, c_r)$ remains conditionally uniform given everything public, so $\sum_i v_i c_i$ is uniform modulo $Q-1$ because $\gcd_i v_i = 1$. One relation suffices!

Everything, therefore, comes down to a single core challenge: \emph{Given $(F_1, F_2)$ and a target $y \in \F_Q^\times$, how do we provably descend $y$ to primes $\le B_* = 2^{\lceil H/\ln 2\rceil}$ in expected time $e^{O(H)}$, where $H \asymp (\ln Q)^{1/3}(\ln\ln Q)^{2/3}$, all the way up to $n = o((\ln p/\ln\ln p)^2)$?} Here are the five walls we hit along the way, and how each one fell:

\begin{enumerate}
  \item \textbf{Wall 1: The modulo-$p$ coefficient box explosion, and the common-root lattice miracle (Section~\ref{sec:lattice}).}
  In prime-field descent ($n=1$), $\alpha \in \F_p$ is just an integer modulo $p$. When $n > 1$, how do you sample high-degree integer polynomials $F$ of degree $d$ vanishing at $\alpha \in \F_{p^n}$? The naive reflex is to write $F(X) = A(X) f(X)$ or adjust coefficients by multiples of $p$. Either way, fixing coefficients modulo $p$ forces the coefficients of $F$ to have size at least $p = e^L$. Then $\ln|\Res(u, F)| \ge (\deg u) L$; even at $\deg u \approx k$, balancing the descent forces $n \le (\ln p)^{3/2-\epsilon}$.

  \emph{How we broke it:} Do not constrain coefficients modulo $p$ individually---impose \emph{only the single $\F_Q$-linear equation} $a(\alpha) = 0$ on $\Z[X]_{<j}$! This defines the \emph{common-root lattice} $\Lambda_j$ of determinant $p^n = e^{nL}$. In dimension $m_0 = 2\max(D, n)$, the average log-length per dimension is not $L = \ln p$, but $R \asymp (nL)/m_0 \ll L$ whenever $n < D$! For a random full-degree $\alpha$, Minkowski's second theorem and LLL hand us a basis of radius $e^{30R} \ll p$. And when $n \ge D$ (where $m_0 = 2n$ can actually exceed $R$, so an LLL factor of $2^{m_0}$ would blow up!), we don't even run LLL: the elementary unitriangular basis $\{pX^i\}_{i<n} \cup \{X^i - r_i(X)\}_{i\ge n}$ already has coordinates $\le p \le e^{2R}$ with \emph{zero} $2^{m_0}$ penalty! Even better, a second algebraic gift drops out for free (Lemma~\ref{lem:slice-translation}(2)): whenever a candidate polynomial $u$ satisfies $u(\alpha) \ne 0$ in $\F_Q$, the evaluation map $\Lambda_{b+1} \to \Z[\theta]$ ($\psi \mapsto \psi(\theta)$ in $K = \Q(\theta)$) is \emph{surjective onto the entire power order $\Z[\theta]$}! That eliminates a catastrophic $p^m$ factor from the ray-class conductor $\fm$.

  \item \textbf{Wall 2: Skewed internal lattices and ``parasitic'' low-degree factors (Section~\ref{sec:common-factor}).}
  Suppose an ancestor polynomial $v$ produced a large prime $q \mid \Res(v, F_i)$ corresponding to a common root $s \in \F_q$. To cancel $q$, we need degree-$m_1$ polynomials $u$ vanishing at $s \bmod q$ with tiny coefficients---or rather, tiny \emph{Mahler measure} $\cM(u)$, since $|\Res(u, F)| \approx \cM(u)^d e^{m_1 z}$ depends on $u$ primarily through $\cM(u)^d$! Naturally, one looks at the evaluation lattice $L_{s,k} = \{a \in \Z[X]_{<k} : a(s) \equiv 0 \pmod q\}$ of determinant $q = e^t$. Its shortest vector $b_1$ has length $\le q^{1/k} \sqrt{k}$, so $\ln\norm{b_1}_2 \approx t/k$. Great! Except to sample \emph{many} independent candidates without revealing structure, we need a full-dimensional box, not one vector. What if $L_{s,k}$ is horribly skewed? Imagine $s \bmod q$ happens to be a root of a tiny quadratic $g(X) = X^2 + X + 1 \equiv 0 \pmod q$. Then $g(X), Xg(X), \dots, X^{k-3}g(X)$ give $k-2$ tiny vectors of length $\sqrt{3}$ in $L_{s,k}$, forcing the last two successive minima to absorb the entire determinant $q$ and have length $\sim q^{1/2}$ instead of $q^{1/k}$! Trying to rule out all skewed lattices forces $k^2 \ln x = o(H)$, which once again blocks $n$ well below $(\ln p)^2$.

  \emph{How we broke it:} Embrace the skew instead of fighting it! Compute an HKZ basis $b_1, \dots, b_k$ of $L_{s,k}$ and take the first $r = \lceil 31k/32\rceil$ vectors. By Minkowski's second theorem, $\lambda_r^{k/32} \le q(C\sqrt{k})^k$, so \emph{all} of $b_1, \dots, b_r$ have length $\le e^{32t/k + O(\ln k)}$. Now extract their rational greatest common divisor $G_{\mathrm{gcd}}(X) \in \Z[X]$, which has tiny degree $\le k - r \le k/32$. There are only two possibilities:
  \begin{itemize}
    \item \emph{Case A ($G_{\mathrm{gcd}}(s) \equiv 0 \pmod q$):} Then $s \bmod q$ is genuinely trapped inside an irreducible factor $f \mid G_{\mathrm{gcd}}$ of degree $b \le k/32$ and Mahler measure $\cM(f) \le \cM(b_1) \le \norm{b_1}_2 \approx e^{t/k}$. Using Cauchy--Binet duality (Lemma~\ref{lem:short-multiple}), any low-measure irreducible $f$ possesses a short multiple $w \in f\Z[X]$ of degree $< 2b \le k/16$ and norm $\le C b \cM(f)^2 \approx e^{2t/k}$. Since $q \mid \Res(v, w) \ne 0$, counting all possible $w$ shows that fewer than $e^{j/4}$ primes $q$ in $t \in [j, j+1)$ can suffer this fate! We simply forbid those ultra-rare primes one step earlier.
    \item \emph{Case B ($G_{\mathrm{gcd}}(s) \not\equiv 0 \pmod q$):} This is the magic case! Divide out the parasitic factor: $B_i = b_i / G_{\mathrm{gcd}} \in \Z[X]$. Because $G_{\mathrm{gcd}}(s) \not\equiv 0 \pmod q$, every $B_i$ \emph{still vanishes at $s \bmod q$}, and $B_1, \dots, B_r$ are now \emph{globally coprime} in $\Q[X]$! By Bézout's identity, their shifts $X^j B_i$ span all of $\Q[X]_{<2k}$. The raw coefficients of $B_i$ might be ugly if $G_{\mathrm{gcd}}$ had small Mahler measure and messy factors, \emph{so we never bound $B_i$ in the standard norm}---we bound candidates $u$ in the multiplied-back norm $\norm{u}_G := \norm{G_{\mathrm{gcd}} u}_2$! Because Mahler measure is multiplicative and $\cM(G_{\mathrm{gcd}}) \ge 1$, we get $\cM(u) \le \cM(G_{\mathrm{gcd}})\cM(u) = \cM(G_{\mathrm{gcd}} u) \le \norm{u}_G \le e^{36t/k + O(\ln x)}$. That single trick relaxes $k^2\ln x = o(H)$ to $k\ln x = o(H)$ and unlocks the full $(\ln p/\ln\ln p)^2$ barrier!
  \end{itemize}

  \item \textbf{Wall 3: Proving smoothness without smoothness heuristics via infinite-order Hecke characters and flat-topped tents (Section~\ref{sec:hecke-box}).}
  How do you \emph{prove} that $\Res(u, F)$ factors into primes $\le e^{0.9Y}$ as $F$ varies in a slice, without assuming NFS heuristics? The key perspective shift is to switch fields: do not look at $\Res(u, F)$ inside the fixed global field $K_1$ or $K_2$ (where $F$ is fixed and $u(\beta_i)$ is a high-degree polynomial in $u$'s coefficients); look inside the \emph{candidate's own root field} $K = \Q(\theta)$ ($\deg K = m$, $u(\theta) = 0$), where $\Res(u, F) = \pm N_{K/\Q}(F(\theta))$ and $F(\theta)$ is \emph{linear} in the free shift polynomial $\psi$ ($F(\theta) \mapsto F(\theta) + 2V(\theta)\psi(\theta)$)!

  As $\psi$ varies over a box, $z = F(\theta) + 2V(\theta)\psi(\theta)$ sweeps through an archimedean box $D \subset K_\infty = \R^{r_1} \times \C^{r_2}$ inside a congruence coset modulo $\fm = (2V(\theta))\fD$. Counting ideals $(z)$ formed by $l$ prime ideals in $(0.6Y, 0.9Y)$ inside a thin box $D \subset K_\infty$ cannot be done with finite-order ray-class characters alone: in a field of growing degree $m$, units can stretch one embedding by $e^{1000}$ and shrink another by $e^{-1000}$ while preserving the ideal $(z)$! To localize $z_\infty \in D$, we expand in Fourier series on the compact idele-class kernel $G^0$, which brings in \emph{infinite-order} continuous unitary Hecke characters carrying archimedean angular and radial frequencies. Hu's zero-free half-plane $\Re s > 7/8$~\cite{Hu2026} gives an exponential saving $e^{-v/16}$ on every non-norm-twist character uniformly in $m$. Finally, convolving $l-1$ narrow tent weights $b_1, \dots, b_{l-1}$ (half-width $h_{\mathrm{tent}} = (1000l^2)^{-1}$) with \emph{one} wide flat-topped trapezoid $b_l$ makes $(b_1 * \cdots * b_l)(v-u) \equiv h_{\mathrm{tent}}^{l-1}$ completely flat on $|v-u| \le 1/50$. As a result, whatever small-prime factor $\fB$ divides $(z)$, the remaining norm budget lands right on the flat top, making the smooth density $\nu_u$ \emph{completely independent of the congruence coset and small-prime part}!

  \item \textbf{Wall 4: Roots far from the unit circle and the linear coarea transfer (Section~\ref{sec:scaled-slices}).}
  Solving Wall 2 created a nasty side effect: when we quotient out $G_{\mathrm{gcd}}$, we lose control of where the roots $\theta_1, \dots, \theta_m \in \C$ of $u$ sit! Some roots may have $|\theta_i| \ll 1$, others $|\theta_i| \gg 1$, and $V_0(\theta_i)$ may be tiny at one conjugate. If you tile $K_\infty$ by boxes $D'$ small enough that $F(\theta_i)$ barely changes across $D'$, the box width $L_i$ at an ill-conditioned place can be \emph{much smaller than the lattice spacing} of the image lattice $\cE = 2V(\theta)\Z[\theta]$! In such a needle-thin box $D'$, standard lattice-point counting ($\#(D' \cap \cE) \approx \vol(D')/\det\cE$) is \emph{completely false}---most boxes contain $0$ lattice points and a few contain many!

  \emph{How we broke it:} Notice that Theorem~\ref{thm:hecke-box} already gives an asymptotic for the \emph{smooth-weighted} sum $\sum_{y \in (F(\theta)+\cE)\cap D'} W((y)) \approx \nu_u \vol(D')/\det\cE$ without needing unweighted lattice-point counts in $D'$! All we still need is to know how many discrete shifts $\psi \in \Lambda_{b+1} \cap [-U, U]^{b+1}$ map to each $y \in D'$. By synthesizing a real interpolating polynomial $H_* \in \R[X]_{\le b}$ using \emph{top-down} synthetic division when $|\theta_i| \le 1$ and \emph{bottom-up} synthetic division shifted to degree $b$ when $|\theta_i| > 1$ (Lemma~\ref{lem:real-interp}(2)), every power of $r_i = \max(1, |\theta_i|)$ cancels out identically! This lets us sandwich the discrete preimage count of $y \in D'$ between the continuous $(b+1-m)$-dimensional kernel-slice volumes $p_\pm(y')/\det\cN$ at \emph{every} real point $y' \in D'$. Averaging over $y' \in D'$ and summing over all boxes $D'$ collapses $\sum_{D'} \int_{D'} p_\pm(y')\,dy' = \int p_\pm(y')\,dy' = J \vol(C_\pm)$ by the \emph{linear coarea formula}, transferring the Hecke box count back to the discrete coefficient cube without ever counting unweighted lattice points in $D'$!

  \item \textbf{Wall 5: Escaping sibling conditioning, full-rank heuristics, and general integer factoring (Sections~\ref{sec:descent}--\ref{sec:dovetailing} and Appendix~\ref{app:smooth-only}).}
  In a multi-branch descent tree, if you condition on ``Branch 1 succeeded'' before analyzing Branch 2, you condition $F_1, F_2$ on a complicated global event and destroy the slice structure. In Lemma~\ref{lem:success-rate}, we avoid this via a clean bottom-up decoupling: on the high-probability event $Z = \sum_u Z_u \ge \mu/2$, the probability of picking $u$ is bounded pointwise by $3Z_u/\mu$, which depends \emph{only} on $u$'s own evaluations! Integrating from leaves to root bounds the probability of ever encountering $Z < \mu/2$ along any active path while conditioning solely on the ancestor chain of a single path at a time. Furthermore, Appendix~\ref{app:smooth-only} shows that even the two calls to $L[1/3]$ integer factorization (factoring $Q-1$ and factoring $O(x)$-bit resultants) can be bypassed under Hu's strip and classical genus-2 Jacobian counting alone, while Appendix~\ref{app:classical-subfields} provides an entirely classical $L[1/2, \sqrt{2}]$ subfield-torus bound requiring no recent preprints at all.
\end{enumerate}

\subsection{Five Instructive Traps (Why Simpler Shortcuts Fail)}\label{sec:traps}

For readers verifying the necessity of our definitions, it is helpful to keep five miniature warnings in mind:
\begin{itemize}
  \item \textbf{Trap 1 (Why we never filter rows by runtime or post-timeout conditioning):} If an analysis replaced the smooth weight $W$ by a \emph{post-timeout conditional smooth probability} inside the Hecke moment calculation, or branched on data correlated with the hidden tags $c_i$, both Fourier orthogonality and tag uniformity would break. In Section~\ref{sec:descent} we never filter rows by runtime, and in Appendix~\ref{app:smooth-only} we analyze timed smoothness testing exclusively via \emph{first-divergence coupling} against the untimed ideal process.
  \item \textbf{Trap 2 (Why non-maximality of $\Z[\beta_i]$ at $q$ does not break unique cancellation):} Our global fields $K_i = \Q[\beta_i]$ have huge degree $d$, so we never factor $\disc(F_i)$ and never compute the full maximal order $\cO_{K_i}$. Could a prime $q > B_*$ divide the index $[\cO_{K_i} : \Z[\beta_i]]$, causing $u(\beta_i)$ and $v(\beta_i)$ to share a common root $s \bmod q$ yet vanish at \emph{different} prime ideals of $\cO_{K_i}$ above $q$? Lemma~\ref{lem:cancellation} proves this cannot happen when $q \parallel \Res(v, F_i)$: writing $v(X) = (X-s)g(X) + q c(X)$ shows $v(\beta_i) \in (q, \beta_i - s)\cO_{K_i}$, and because $v_q(N(v(\beta_i))) = 1$, $(q, \beta_i - s)\cO_{K_i}$ is forced to equal the \emph{unique} degree-one prime ideal $\fq \mid v(\beta_i)\cO_{K_i}$ (so $\Z[\beta_i]$ is automatically locally regular at $\fq$), which likewise divides $u(\beta_i) \in (q, \beta_i - s)\cO_{K_i}$!
  \item \textbf{Trap 3 (Why roots of unity $\zeta_j \in \mu(K_j)$ need not lie in $\Z[\beta_j]$):} Even for monic $F_j$ irreducible modulo $2$ (e.g.\ $F_j(X) = X^2 + 5X + 25 = (X - 5\omega)(X - 5\omega^2)$ with $\omega = e^{2\pi i/3}$), a root of unity $\omega = \beta_j / 5 \in \mu(K_j)$ need not lie in $\Z[\beta_j]$! Thus one cannot apply $\iota_j : \Z[\beta_j] \to \F_Q$ to $\zeta_j = \prod_i z_{i,j}^{v_i}$ by writing $\zeta_j$ as a polynomial in $\beta_j$. Instead, every $z_{i,j}$ already lives in the localized subring $R_{j,\alpha} = \{A/B : A, B \in \Z[\beta_j],\, \iota_j(B) \ne 0\} \subset K_j$, so raising to $(2d^2)!$ yields the exact identity $\prod_i z_{i,j}^{(2d^2)!v_i} = \zeta_j^{(2d^2)!} = 1$ inside $R_{j,\alpha}^\times$ \emph{before} applying the group homomorphism $\iota_j : R_{j,\alpha}^\times \to \F_Q^\times$.
  \item \textbf{Trap 4 (Why $\R$-linear dependence in $\R^M$ does not automatically give a $\Z$-relation):} Two real numbers like $\ln 2, \ln 3 \in \R^1$ are $\R$-linearly dependent yet satisfy no nonzero integer relation! In Proposition~\ref{prop:unit-rel}, why do $r = 2d(1+B_*)+1$ vectors $w_i \in \R^{2d(1+B_*)}$ necessarily have a nonzero \emph{integer} relation $v \in \Z^r$? Because the uniform Mahler/unit gap $\norm{\sum c_i w_i}_2 \ge \delta = 5^{-d^2}/8 > 0$ (for $\sum c_i w_i \ne 0$) forces the additive subgroup $L = \sum_{i=1}^r \Z w_i \subset \R^{2d(1+B_*)}$ to be \emph{discrete}, and every discrete subgroup of $\R^M$ is a free $\Z$-lattice of $\Z$-rank $\le M < r$!
  \item \textbf{Trap 5 (Why root descent only eliminates side $1$, while root weight checks both sides):} At the root we start from $(\xi_1(u_0), 1) \in K_1^\times \times K_2^\times$, whose product under $(\iota_1, \iota_2)$ is $u_0(\alpha)\cdot 1 = y$. Notice that the second coordinate is $1$, \emph{not} $\xi_2(u_0)$! Thus we only launch child requests for primes $q > B_*$ dividing $\Res(u_0, F_1)$ (side~$1$); launching requests for $\Res(u_0, F_2)$ at the root would inject uncancelled poles into side~$2$. Nevertheless, the root acceptance weight $Z_{u_0} = X_{u_0}^{(1)}X_{u_0}^{(2)}$ still checks side~$2$ so that $u_0$ enters the ancestor product $V_0$ with controlled primes $> T$ on both sides.
\end{itemize}

Figure~\ref{fig:pipeline} maps out the end-to-end architecture, and Tables~\ref{tab:comparison} and~\ref{tab:glossary} compare Theorem~\ref{thm:main} against prior unconditional bounds and summarize our global notation.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  node distance=7mm and 5.5mm,
  box/.style={rectangle, rounded corners=3pt, draw=primary!80, fill=calloutbg, thick,
              text width=3.95cm, align=center, font=\small, inner sep=5pt, minimum height=1.1cm},
  widebox/.style={rectangle, rounded corners=3pt, draw=accent, fill=noteboxbg, thick,
              text width=8.45cm, align=center, font=\small, inner sep=5pt, minimum height=1.05cm},
  arrow/.style={-{Stealth[length=2.3mm]}, thick, color=primary!85}
]
  \node[box] (in) {\textbf{Input}\\Odd $p$, irred.\ $f$ ($\deg n$),\\$g, h \in \F_Q^\times$};
  \node[box, right=of in] (lat) {\textbf{Sec.~\ref{sec:lattice}: Common Root}\\Find $\alpha$, short bases $\Lambda_j$;\\sample $F_1, F_2 \in 2\Lambda_d$-coset};
  \node[box, right=of lat] (root) {\textbf{Sec.~\ref{sec:lattice}, \ref{sec:descent}: Root Lift}\\Hide $y_i = b^{a_i} w^{c_i}$;\\lift to monic $u_0(\alpha)=y_i$};

  \node[box, below=9mm of root] (hkz) {\textbf{Sec.~\ref{sec:common-factor}: Candidates}\\HKZ on $L_{s,k}$, quotient $G_{\mathrm{gcd}}$;\\filter \& resample list};
  \node[box, left=of hkz] (hecke) {\textbf{Sec.~\ref{sec:hecke-box}--\ref{sec:scaled-slices}: Moments}\\Uniform Hecke box count\\+ coarea slice transfer};
  \node[box, left=of hecke] (cancel) {\textbf{Sec.~\ref{sec:descent}: Cancellation}\\Unique $\fq \mid q$ in $K_1, K_2$;\\descend all $q > B_*$};

  \node[widebox, below=9mm of hecke] (rel) {\textbf{Sec.~\ref{sec:descent}--\ref{sec:dovetailing} \& App.~\ref{app:smooth-only}: Unit Relation, Dovetailing \& Decoupling}\\
  $r = 2d(1+B_*)+1$ rows $\to$ $\ell$-maximal orders + root isolation $\to$ primitive $v \in \Z^r$;\\
  kill torsion by $(2d^2)!$, recover $\log_b g, \log_b h$ (or mod unfactored $R$ in App.~\ref{app:smooth-only}); dovetail with $(pn)^{O(1)}$~\cite{OddDlog2026}};

  \draw[arrow] (in) -- (lat);
  \draw[arrow] (lat) -- (root);
  \draw[arrow] (root) -- (hkz);
  \draw[arrow] (hkz) -- (hecke);
  \draw[arrow] (hecke) -- (cancel);
  \draw[arrow] (cancel.south) |- (rel.west);
\end{tikzpicture}
\caption{High-level roadmap of the uniform unconditional $L_Q[1/3]$ algorithm and proof.}\label{fig:pipeline}
\end{figure}

\begin{table}[!htbp]
\centering
\caption{Comparison of unconditional discrete logarithm upper bounds across regimes of $Q = p^n$ ($L = \ln p$, $b = \lceil\log_2 Q\rceil$).}\label{tab:comparison}
\small
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{4.1cm} >{\raggedright\arraybackslash}p{3.45cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Regime} & \textbf{Prior Unconditional Bound} & \textbf{Theorem~\ref{thm:main}} & \textbf{Remarks} \\
\midrule
Prime field ($n=1$) & $L_p[2/5, c]$ Las Vegas~\cite{DL25}; $L_p[1/2, 2\sqrt{6}]$ det.~\cite{ZhangGauss2026} & $L_p[1/3, O(1)]$ & Las Vegas; unconditional on GRH and smoothness; outputs $\ord(g)$ even when unsolvable. \\
Medium degree ($n = L^{a+o(1)}$, $0<a<1$) & $L_Q[1/2, 2\sqrt{6}]$ det.~\cite{ZhangGauss2026}; $2^{O(b/\sqrt{\log b})}$ det.~\cite{Sulmone2026} & $\exp\bigl(O(L^{(1+a)/3+o(1)})\bigr)$ & Lowers $L_Q[1/2]$ to uniform $L_Q[1/3]$ across all growing degrees (exponential working space). \\
Large degree ($1 \le a < 2$) & $\widetilde{O}(p^{12} n^{14})$ det.~\cite{LZR2026}; $L_Q[1/2, 2\sqrt{6}]$ det.~\cite{ZhangGauss2026} & $p^{o(1)}$ & Breaks both the $L_Q[1/2]$ and polynomial-in-$p$ barriers throughout $1 \le n = o((L/\ln L)^2)$. \\
Fixed odd char.\ ($p \le n^{O(1)}$) & $(pn)^{O(1)}$ det.~\cite{OddDlog2026,LZR2026} & $(pn)^{O(1)}$ (dovetail) & Retains deterministic polynomial time when $n \gg (L/\ln L)^2$. \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[!htbp]
\centering
\caption{Glossary of recurring notation and parameter scales in the main regime $1 \le n = o((L/\ln L)^2)$.}\label{tab:glossary}
\small
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{2.5cm} >{\raggedright\arraybackslash}p{4.9cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Symbol} & \textbf{Definition / Scale} & \textbf{Intuitive Role} \\
\midrule
$Q, p, n, L$ & $Q = p^n$, $p$ odd prime, $L = \ln p$ & Finite field $\F_Q = \F_p[X]/(f)$ of odd characteristic. \\
$x, \lambda, D$ & $x = n\lceil\log_2 p\rceil$, $\lambda = \lceil\log_2 x\rceil$, $D = \lceil(x/\lambda)^{1/3}\rceil$ & Input bit-length, log-bit-length, and cubic scale parameter. \\
$m_0, R, d$ & $m_0 = 2\max(D, n)$, $R = x/m_0$, $d = 10^{12} m_0$ & Root polynomial degree, per-coefficient log-scale, and global field degree $\deg F_i$. \\
$k, m_1$ & $k = \lceil 100 m_0/D\rceil$, $m_1 = 2k$ & HKZ lattice dimension and internal candidate degree $\deg u$. \\
$z, \omega, \Gamma$ & $z = 10^{25} R$, $\omega = 10^7 R$, $\Gamma = \lambda^4$ & Coefficient log-height of $F_i$, shift margin, and small-prime log-cutoff ($T = e^\Gamma$). \\
$H, W, B_*$ & $H = 10^{36} D\lambda$, $W = x/D$, $B_* = 2^{\lceil H/\ln 2\rceil}$ & Main $L_Q[1/3]$ exponent scale, root prime log-ceiling, and terminal smoothness bound ($H \le \ln B_* < H + \ln 2$). \\
$\Lambda_j, L_{s,k}$ & $\{a \in \Z[X]_{<j} : a(\alpha)=0\}$ and $\{a \in \Z[X]_{<k} : a(s)\equiv 0\bmod q\}$ & Common-root lattice (global) and internal evaluation lattice at $(q, s)$. \\
$G_{\mathrm{gcd}}$ & Primitive rational $\gcd$ of first $\lceil 31k/32\rceil$ HKZ vectors of $L_{s,k}$ & Common factor quotiented out before shifting internal candidates to full dimension. \\
$\Xi, Y, l, h_{\mathrm{tent}}$ & $\Xi = d\ln\cM(u) + mz$, $Y = \max(H, t/4)$, $l = \lfloor 4\Xi/(3Y)\rfloor$ & Target log-norm scale, next prime-band ceiling, slot count, and tent half-width $1/(1000l^2)$. \\
$\fD, \fm, \nu_u$ & $\fD = u'(\theta)\cO_K^\vee$, $\fm = (2V(\theta))\fD$, $\nu_u = C_K(T)Y^{-l}h_{\mathrm{tent}}^{l-1}$ & Different-like ideal, ray-class modulus, and coset-independent smooth density. \\
\bottomrule
\end{tabularx}
\end{table}

\begin{remark}[Prior Precedents and Why $n \asymp (L/\ln L)^2$ Is a Natural Phase Transition]\label{rem:prior}
The primitive exponent-relation and hidden-tag uniformity framework builds directly on the precedent of~\cite{DL25} (specifically XK0--XK4, $T_p$-U, and XK-U), where target elements are embedded into every row rather than claiming single-descent post-processing after precomputation. Companion structural barrier theorems in our research archive confirm that the threshold $n = o((L/\ln L)^2)$ is not an artifact of sloppy constants: at $n \gtrsim (L/\ln L)^2$, $D = (x/\lambda)^{1/3}$ drops below $n^{1/2}$, so even an oracle permitted to inspect all evaluations of $F_1, F_2$ before post-hoc selecting a smooth-resultant descent tree---or combining arbitrary low-height algebraic ratios within a shared projective height budget $H = O(Y^2/\ln x)$---can touch only $\exp(o(Y))$ distinct large primes above $e^Y$. Reaching $n^{O(1)}p^{o(1)}$ above $n \asymp (L/\ln L)^2$ would therefore require a genuinely non-resultant mechanism rather than sharpening constants in~\eqref{eq:scales}.
\end{remark}

\section{Parameters, Common-Root Lattice, and Exact Field Sampling}\label{sec:lattice}

\intuition{Why we switch from modulo-$p$ boxes to a common-root lattice}{In earlier higher-degree descent attempts, forcing $F(\alpha)=0$ by fixing every coefficient modulo $p$ made the sampling box at least $p$ wide, which broke down once $n > (\ln p)^{3/2-\epsilon}$. Here we constrain only a single evaluation $F(\alpha) = 0$ inside the integer lattice $\Lambda_d$. When $n < D$, a random full-degree $\alpha$ yields an LLL basis of radius $e^{30R} \ll p$; when $n \ge D$, the trivial unitriangular basis already has radius $\le e^{2R}$ with no $2^{m_0}$ LLL overhead. Better still, the resulting evaluation map $\Lambda_{b+1} \to \Z[\theta]$ is surjective, so the ideal conductor $\fm$ carries no forced factor of $p^m$.}

\origin{How the Parameter Hierarchy~\eqref{eq:scales} Was Engineered}{Where does the $(x\ln^2 x)^{1/3}$ scale come from? Suppose we represent elements via polynomials of degree $\approx D$, so per-coefficient log-height is $R \approx x/D$. If $F$ has degree $d \propto D$ and coefficient log-height $z \propto R$, then a candidate $u$ of degree $k$ produces a resultant $\Res(u, F)$ of log-size $\Xi \approx d\ln\cM(u) + kz \approx (d/k)t + k R$. To split $\Xi$ into primes below $e^Y$, we must cross $l \approx \Xi/Y$ prime bands, paying a smooth-density factor of roughly $l^{-O(l)} \approx \exp(-O((\Xi/Y)\ln x))$. Balancing the root band ($Y = W = x/D$, $\Xi \approx dz \propto x$, so $\Xi/Y \propto D$) against the candidate-list budget $e^H$ forces $H \propto D\lambda$. Minimizing $D\lambda$ against $W = x/D$ when descending from $W$ down to $H$ in $O(\lambda)$ geometric steps sets $D^2 \lambda \approx x/D$, i.e., $D \asymp (x/\lambda)^{1/3}$ and $H \asymp x^{1/3}\lambda^{2/3}$! When $n$ exceeds $D$, we simply let $m_0 = 2\max(D, n)$ grow with $n$ while scaling $k \propto m_0/D$ so that $d/k \propto D$ and $m_1 z/H \ll D$ remain bounded by $O(D)$ all the way up to $n = o((L/\ln L)^2)$.}

Throughout Sections~\ref{sec:lattice}--\ref{sec:descent}, we work in the regime~\eqref{eq:subpower-regime} with $p \to \infty$ odd, $L = \ln p$, and the parameters in Table~\ref{tab:glossary}:
\begin{equation}\label{eq:scales}
\begin{split}
  x &= n\lceil \log_2 p\rceil, \qquad \lambda = \lceil \log_2 x\rceil, \qquad D = \lceil (x/\lambda)^{1/3}\rceil, \qquad m_0 = 2\max(D, n), \qquad R = x/m_0, \\
  d &= 10^{12} m_0, \qquad k = \lceil 100 m_0 / D\rceil, \qquad m_1 = 2k, \\
  z &= 10^{25} R, \qquad \omega = 10^7 R, \qquad \Gamma = \lambda^4, \qquad H = 10^{36} D\lambda, \qquad W = x/D, \qquad B_* = 2^{\lceil H/\ln 2\rceil}.
\end{split}
\end{equation}
All constants ($10^{12}$, $10^{25}$, $10^{36}$) are deliberately chosen with several orders of magnitude of slack so that every comparison below can be verified by inspection; exponential thresholds are rounded to adjacent powers of $2$ (with $B_*$ explicitly rounded \emph{upward} so that $H \le \ln B_* < H + \ln 2$). At the root of the descent tree we use polynomial degree $m = m_0$ and new-prime log-ceiling $Y = W$. At each internal request with incoming prime $q > B_*$ (which automatically satisfies $H \le \ln B_* < t = \ln q \le W$), we use degree $m = m_1$ and next-band ceiling $Y = \max(H, t/4)$. Every child prime in the new bands has logarithm in $(0.6Y, 0.9Y)$: once $t \le 4H$ we have $Y = H$, so all new-band child primes satisfy $\ln p_i < 0.9H \le \ln B_*$ and terminate immediately! Along any root-to-leaf path, $t$ shrinks by at least $9/40$ per step while $t > 4H$, so the tree depth is $O(\lambda)$ and the sum of $t = \ln q$ along any path is at most $0.9W\sum_{j\ge 0}(9/40)^j < 1.2W \le 2W$.

From~\eqref{eq:subpower-regime}, we have $\lambda = O(\ln L)$ and $n/D^2 \ll (n\lambda^2/L^2)^{1/3} = o(1)$, which immediately implies the asymptotic hierarchy
\begin{equation}\label{eq:asymptotics}
  m_0 = o(D^2), \qquad k\lambda = o(H), \qquad H = o(R), \qquad H = o(L), \qquad W/H \to \infty, \qquad dz = 10^{37} x.
\end{equation}
Notice a crucial subtlety near the upper boundary $n = \frac{L^2}{(\ln L)^2\psi(L)}$ ($\psi(L) \to \infty$) of~\eqref{eq:subpower-regime}: there $m_0 = 2n \gg L \asymp R$, so a naive $2^{m_0}$ factor in the root polynomial's coefficients would overwhelm $e^{O(R)}$. Yet by~\eqref{eq:asymptotics}, the internal degree $m_1 = 2k$ always satisfies $k\lambda = o(H) = o(R)$, so $2^{m_1} = e^{o(R/\lambda)}$ is negligible, while at the root ($n \ge D$) our unitriangular basis below avoids LLL altogether and incurs \emph{no} $2^{m_0}$ factor! For small inputs where any finite-threshold guard fails (for example $p \le \max(3, 2n)$, $k < 64$, or degenerate parameter rounding), the descent branch yields directly to the dovetailed deterministic $(pn)^{O(1)}$ algorithm of Section~\ref{sec:dovetailing}, guaranteeing zero-error termination on every odd prime $p \ge 3$ and every $n \ge 1$.

\subsection{Selecting a Common Root with Short Lattice Bases}

For any full-degree element $\alpha \in \F_Q$ (meaning $\F_p(\alpha) = \F_Q$) and any integer $j \ge m_0$, define the evaluation lattice
\[
  \Lambda_j = \{a \in \Z[X]_{<j} : a(\alpha) = 0 \text{ in } \F_Q\}, \qquad \det \Lambda_j = p^n.
\]

\begin{lemma}[Common-Root Lattice Basis]\label{lem:common-root}
In expected bit-time $x^{O(1)}$, one can find a full-degree element $\alpha \in \F_Q$ together with computable integer bases of $\Lambda_j$ for every $m_0 \le j \le d$ whose fundamental parallelepiped radius (half the sum of Euclidean lengths of the basis vectors) is at most $\exp(100R)$.
\end{lemma}

\begin{proof}
We split into two cases depending on whether $n \ge D$ or $n < D$.

\emph{Case 1: $n \ge D$.} Take any full-degree $\alpha \in \F_Q$ (for instance, the class of $X$ in $\F_p[X]/(f)$). For each $j \ge m_0$, form a basis of $\Lambda_j$ from the $n$ vectors $p, pX, \dots, pX^{n-1}$ together with the unitriangular vectors $X^i - r_i(X)$ for $n \le i < j$, where $r_i \in \Z[X]_{<n}$ has coefficients in $[0, p)$ representing $\alpha^i$. Every coordinate has magnitude $\le p$. Since $m_0 = 2n$, we have $R = \lceil\log_2 p\rceil / 2$, hence $\ln p \le (2\ln 2)R < 2R$, and summing Euclidean lengths over $j \le d = 10^{12}m_0$ gives parallelepiped radius $\le d^{3/2} e^{2R} \ll \exp(100R)$ without ever paying $2^{m_0}$.

\emph{Case 2: $n < D$.} Sample nonzero $\alpha \in \F_Q^\times$ uniformly at random and check (i) that $\alpha$ has full degree $n$ over $\F_p$, and (ii) that the LLL basis below achieves the radius bound. The fraction of elements lying in proper subfields is $o(1)$ (and $0$ when $n = 1$). Set $a = (n\ln p)/m_0 \le R$. Because $m_0 = 2D > 2n$, we have $e^a = p^{n/(2D)} < \sqrt{p} < p$. Thus any nonzero vector in $\Lambda_{m_0}$ of Euclidean norm $< e^a/x^2$ has all coordinates of absolute value $< p$, so its reduction modulo $p$ is a nonzero polynomial of degree $< m_0$ and has at most $m_0$ roots in $\F_Q$. By a union bound over all such integer vectors,
\[
  \Pr_\alpha\bigl(\lambda_1(\Lambda_{m_0}) < e^a/x^2\bigr)
  \le \frac{m_0\bigl(1 + 2e^a/x^2\bigr)^{m_0}}{p^n - 1} = o(1),
\]
because $e^{a m_0} = p^n$ and $a \asymp R \gg H \gg \lambda$. Whenever $\lambda_1(\Lambda_{m_0}) \ge e^a/x^2$, Minkowski's second theorem bounds the last successive minimum by
\[
  \ln \lambda_{m_0}(\Lambda_{m_0}) \le a + 2(m_0 - 1)\ln x + m_0\ln(C\sqrt{m_0}).
\]
Running $3/4$-LLL produces a basis whose longest vector has length at most $2^{m_0}\lambda_{m_0}(\Lambda_{m_0})$. Here $m_0 = 2D$ satisfies $m_0 \ln x / R = 4D^2\ln x / x = o(1)$, so $2^{m_0}$ and the polynomial overhead are tiny compared to $e^R$, giving a parallelepiped radius $\le e^{30R}$ for $\Lambda_{m_0}$. For $m_0 < j \le d$, take any $r_i \in \Z[X]_{<n}$ evaluating to $\alpha^i$, round $r_i$ into the fundamental parallelepiped of $\Lambda_{m_0}$ to obtain $\tilde r_i \in \Z[X]_{<m_0}$ with $\tilde r_i(\alpha) = \alpha^i$ and $\norm{\tilde r_i}_2 \le e^{30R}$, and append $X^i - \tilde r_i(X)$ for $m_0 \le i < j$; the total radius across $j \le d$ vectors stays well below $e^{100R}$. Coordinate conversion between $f$ and $\alpha$ takes $\F_p$-linear algebra, and all rounding uses exact rational arithmetic.
\end{proof}

Randomness is used only once to select a valid $\alpha$; every subsequent estimate holds uniformly for that fixed $\alpha$.

\subsection{Root Representatives and Exact Sampling of the Two Number Fields}

For any target $y \in \F_Q^\times$, we lift $y$ to a monic degree-$m_0$ polynomial $u_0 \in \Z[X]$ satisfying $u_0(\alpha) = y$, with lower coefficients prescribed modulo $6$ so that $u_0$ has odd constant term and is irreducible modulo $3$ (hence irreducible over $\Q$). Since $p > 3$, the solution set is a coset of $6\Lambda_{m_0}$. Rounding via the short basis of Lemma~\ref{lem:common-root} (notice that in Case~1, rounding high coordinates $n \le i < m_0$ in the unitriangular basis leaves residuals in $[-3, 3]$ and only accumulates $p$-sized residuals on the bottom $n$ coordinates!) gives
\begin{equation}\label{eq:u0-norm}
  \ln\norm{u_0}_1 \le 200R.
\end{equation}

To define our two global number fields $K_1, K_2$, fix a monic irreducible polynomial of degree $d$ over $\F_2$ (found in polynomial expected time by random trials and Frobenius irreducibility testing). We sample two monic degree-$d$ polynomials $F_1, F_2 \in \Z[X]$ independently from the coset of $2\Lambda_d$ specified by $F(\alpha) = 0$ and matching this fixed irreducible modulo $2$ (which guarantees irreducibility over $\Q$ and $2 \nmid \Res(u, F)$). Let $M$ be a power of $2$ with $\ln M = z + O(1)$, set $B = x^{10}$, and assign on $\norm{F}_\infty \le M x^8$ the smooth product weight
\begin{equation}\label{eq:F-weight}
  \wt(F) = \prod_{i=0}^{d-1} \left(1 - \frac{|F_i|}{BM}\right)^B.
\end{equation}

\begin{lemma}[Exact Polynomial-Time Sampling of $F_1, F_2$]\label{lem:F-sampling}
One can sample $F$ from the exact distribution proportional to~\eqref{eq:F-weight} on the $2\Lambda_d$-coset restricted to $\norm{F}_\infty \le M x^8$ in expected bit-time $x^{O(1)}$.
\end{lemma}

\begin{proof}
First draw $w \in \Z^d$ with independent coordinates truncated to $|w_i| \le M x^9$ according to~\eqref{eq:F-weight}, using uniform integer proposals and exact rational rejection per coordinate (on $|w_i| \le M/2$, the weight is $\ge (1 - (2B)^{-1})^B \ge 1/2$, so the acceptance rate is $\gg x^{-9} \gg 1/B$ with numerator/denominator bit-length $x^{O(1)}$). Next, round $w$ into the unique half-open fundamental parallelepiped cell of $2\Lambda_d$ centered at a coset point $v$. Reject if $\norm{v}_\infty > M x^8$; otherwise accept $v$ with probability $\wt(v)/(2\wt(w))$. Because the cell diameter is at most $e^{101R}$ while $M \asymp e^z = e^{10^{25}R}$, we have $\wt(v)/\wt(w) \in 1 + O(d e^{101R}/M) = 1 + O(e^{-z/2})$, so the acceptance probability lies in $[0, 1]$ and equals $\frac{1}{2}(1 + O(e^{-z/2}))$. Every admissible $v$ has the exact same number $\det(2\Lambda_d) = 2^d p^n$ of integer preimages $w$ in its half-open cell, all strictly inside $\norm{w}_\infty \le M x^9$; summing over cells gives the exact target distribution without any total-variation approximation error. Since $\norm{w}_\infty \le M x^2/2$ holds with probability $1 - o(1)$, the expected number of trials is $O(1)$.
\end{proof}

\subsection{Slice Translation, Exact Surjectivity, and Unweighted Single-Prime Bound}

Let $V \in \Z[X]$ be a product of distinct primitive monic polynomials (the ancestors along a path, optionally multiplied by one distinct sibling at the same level; $V = 1$ at the root), and fix the complete algebraic evaluations $F(\theta_v)$ for every $v \mid V$ (equivalently, fix $F \bmod V$ in $\Q[X]$). Let $u$ be a monic irreducible polynomial of degree $m$ coprime to $V$ with $u(\alpha) \ne 0$, root $\theta$, and power order $\cR = \Z[\theta]$. Set $b = d - 1 - \deg V$ (so $b + 1 - m \ge m_0$) and $U = \lfloor \exp(z - \omega)\rfloor$.

\begin{lemma}[Slice Translation, Exact Sequence, and Single-Prime Bound]\label{lem:slice-translation}
Assume $\deg V \le 2m_0$, $\ln\norm{V}_1 \le 300R$, and $\ln\norm{u}_1 \le 200R$.
\begin{enumerate}
  \item For any slice of $F$ intersecting $\norm{F}_\infty \le M x^6$ and any function $L: \text{slice} \to [0, 1]$,
  \begin{equation}\label{eq:translation}
    \E[L(F)] = \E_F \E_\psi\bigl[L(F + 2V\psi)\bigr] + O(e^{-\omega/2}),
  \end{equation}
  where $\psi$ is uniform on $\Lambda_{b+1} \cap [-U, U]^{b+1}$ (this shift is a proof device only; the algorithm never samples $\psi$). If the slice intersects $\norm{F}_\infty \le M x^2$, the conditional probability of $\norm{F}_\infty > M x^6$ is at most $e^{-x^6/2}$, and unconditionally $\Pr(\norm{F}_\infty > M x^2) \le e^{-\Omega(x^2)}$.
  \item There is a short exact sequence of lattices
  \begin{equation}\label{eq:exact-seq}
    0 \longrightarrow u\Lambda_{b+1-m} \longrightarrow \Lambda_{b+1} \xrightarrow{\ \psi \mapsto \psi(\theta)\ } \cR \longrightarrow 0,
  \end{equation}
  whose kernel $u\Lambda_{b+1-m}$ has a fundamental parallelepiped of radius at most $e^{400R}$. Setting $c_* = 2V(\theta)$, $\fD = u'(\theta)\cO_K^\vee \subseteq \cR$, and $\fm = (c_*)\fD$, we have
  \begin{equation}\label{eq:conductor}
    \Delta_K N\fm = 2^m |\Res(u, V)\disc(u)|.
  \end{equation}
  \item For every prime $r \nmid 2p\Res(u, V)$ and fixed $F$,
  \begin{equation}\label{eq:single-prime}
    \Pr_\psi\bigl(r \mid \Res(u, F + 2V\psi)\bigr) \le m\bigl(r^{-1} + e^{-z/3}\bigr).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The shift $F \mapsto F + 2V\psi$ preserves $F(\alpha) = 0$, $F \bmod 2$, and every $F(\theta_v)$ for $v \mid V$, with $\norm{2V\psi}_\infty \le M e^{-\omega + 301R}$. On $\norm{F}_\infty \le M x^8/2$, the log-weight ratio changes by $O(d e^{-\omega + 301R}) = O(e^{-2\omega/3})$. On a slice meeting $\norm{F}_\infty \le M x^6$, that interior point has weight $\ge \exp(-2dx^6)$ while the total lattice count is $\exp(O(dz))$ with $d = O(x)$, so the tail outside $M x^8/2$ has conditional mass $\le e^{-x^8/4}$. Comparing forward and reverse shifts proves~\eqref{eq:translation}; the $M x^2$ bounds follow identically.

(2) Given any element of $\cR = \Z[\theta]$, lift it to its unique representative $h_0 \in \Z[X]_{<m}$. Because $u(\alpha) \ne 0$ in $\F_Q$, there exists $a \in \Z[X]_{<n}$ such that $u(\alpha)a(\alpha) = -h_0(\alpha)$ in $\F_Q$; since $m + n - 1 \le 2m_0 \le b$, the polynomial $\psi = h_0 + ua$ lies in $\Lambda_{b+1}$ and evaluates at $\theta$ to $h_0(\theta) + 0 = h_0(\theta)$! Monicity of $u$ and $u(\alpha) \ne 0$ identify the kernel as $u\Lambda_{b+1-m}$, whose fundamental parallelepiped radius is at most $\norm{u}_1$ times that of $\Lambda_{b+1-m}$, hence $\le e^{200R} e^{100R} \ll e^{400R}$ by Lemma~\ref{lem:common-root}. Because $u$ is monic, the trace-dual basis of $\cR$ is generated by the coefficients of $u(X)/(u'(\theta)(X-\theta)) \in \cR[X]$, giving $\fD = u'(\theta)\cO_K^\vee \subseteq \cR$ with $N\fD = |\disc(u)|/\Delta_K$; multiplying by $N(c_*) = 2^m |\Res(u, V)|$ yields~\eqref{eq:conductor}. Note that $p$ is absent from~\eqref{eq:conductor}, so $p$ could divide $\Res(u, F)$; we therefore place $p$ in the forbidden set for all new prime bands (and by~\eqref{eq:asymptotics}, $H = o(L)$ implies $p > B_* > T$, so $p$ exceeds $T$ and cannot appear in the small-prime set $\cS$ either).

(3) Since $r \nmid p$, the lattice index $[\Z^{b+1} : \Lambda_{b+1}] = p^n$ is coprime to $r$. Thus for each root $\bar\theta \in \overline{\F}_r$ of $u \bmod r$, some short basis vector $e$ of $\Lambda_{b+1}$ has $e(\bar\theta) \not\equiv 0 \pmod r$, while $2V(\bar\theta) \not\equiv 0 \pmod r$. Partitioning $\Lambda_{b+1} \cap [-U, U]^{b+1}$ into integer lines parallel to $e$, a line of length $a$ has at most $a/r + 1$ solutions to $(F + 2V\psi)(\bar\theta) \equiv 0 \pmod r$. Line endpoints lie in a boundary layer of thickness $e^{100R}$, occupying fraction $\le e^{-z/3}$ of $[-U, U]^{b+1}$. Summing over the at most $m$ roots $\bar\theta$ gives~\eqref{eq:single-prime}.
\end{proof}

\section{Internal Candidates via Common-Factor Quotienting}\label{sec:common-factor}

\intuition{How to survive a skewed internal lattice}{At an internal node $(q, s)$, we need degree-$m_1$ polynomials $u$ with $u(s) \equiv 0 \pmod q$ and small Mahler measure. Earlier approaches demanded a short \emph{full} basis of $L_{s,k}$, which broke down unless $k^2 \ln x = o(H)$. In reality, the only way $L_{s,k}$ can lack a short full basis is if its first $\lceil 31k/32\rceil$ short vectors share a nontrivial polynomial common factor $G_{\mathrm{gcd}}$. If $G_{\mathrm{gcd}}(s) \equiv 0 \pmod q$, we forbid $q$ ahead of time (and prove via a Cauchy--Binet short-multiple lemma that at most $e^{j/4}$ primes in $\ln q \in [j, j+1)$ can be bad). Otherwise, dividing out $G_{\mathrm{gcd}}$ leaves coprime polynomials that still vanish at $s \bmod q$; shifting them spans all of $\Q[X]_{<2k}$, and measuring candidate size by $\norm{G_{\mathrm{gcd}}\,\cdot\,}_2$ keeps the Mahler measure tiny because Mahler measure is multiplicative!}

At an internal node we are given an irreducible parent $v$ ($\deg v \ge k$, $\deg v, \ln(2\norm{v}_1) \le x^{O(1)}$), a prime $q > B_*$ (so $t = \ln q > H$), and a root $s \in \F_q$ of $v \bmod q$. Define
\[
  L_{s,k} = \{a \in \Z[X]_{<k} : a(s) \equiv 0 \pmod q\}, \qquad \det L_{s,k} = q.
\]
By~\eqref{eq:asymptotics}, we have $k \ln x = o(H)$ (we do \emph{not} assume $k^2 \ln x = o(H)$).

\begin{lemma}[Short Multiple of Low-Measure Irreducibles]\label{lem:short-multiple}
Let $f \in \Z[X]$ be primitive and irreducible of degree $b \ge 1$, with Mahler measure $\cM(f) = |\lc(f)|\prod_i \max(1, |\theta_i|)$. There exists a nonzero multiple $w \in f\Z[X]$ satisfying
\begin{equation}\label{eq:short-multiple}
  \deg w < 2b, \qquad \norm{w}_2 \le C b\, \cM(f)^2,
\end{equation}
for an absolute constant $C > 0$.
\end{lemma}

\begin{proof}
Set $N = 2b$. Form the $b \times N$ row matrix $T$ whose rows are the coefficients of $f, Xf, \dots, X^{b-1}f$, and the $b \times N$ evaluation matrix $E$ with entries $\theta_i^j$ ($1 \le i \le b$, $0 \le j < N$). Because the row spaces of $T$ and $E$ are orthogonal complements under the standard bilinear pairing, complementary $b \times b$ minors are proportional up to sign; comparing the last $b$ columns of $T$ (lower triangular with diagonal $\lc(f)$) against the first $b$ columns of $E$ (Vandermonde on $\theta_1, \dots, \theta_b$) identifies the proportionality ratio as $|\lc(f)|^b / \bigl|\prod_{i<j}(\theta_i - \theta_j)\bigr|$. By Cauchy--Binet and Hadamard's inequality,
\[
  \sqrt{\det(TT^{\mathsf{T}})}
  = \frac{|\lc(f)|^b}{\bigl|\prod_{i<j}(\theta_i - \theta_j)\bigr|}\sqrt{\det(EE^*)}
  \le \frac{|\lc(f)|^b}{|\lc(f)|^{1-b}}\, N^{b/2} \prod_{i=1}^b \max(1, |\theta_i|)^{N-1}
  = N^{b/2}\,\cM(f)^{2b-1},
\]
using the nonzero integer discriminant bound $|\disc(f)| = |\lc(f)|^{2b-2}\prod_{i<j}|\theta_i - \theta_j|^2 \ge 1$. Applying Minkowski's first theorem to the rank-$b$ lattice generated by $T$ yields~\eqref{eq:short-multiple}. (Notice why this duality step is essential: the classical factor-height bound $\norm{f}_2 \le 2^b \cM(f)$ carries an exponential $2^b$ factor that would fail in our maximum-degree regime, whereas doubling the degree from $b$ to $2b$ replaces $2^b$ by $Cb\,\cM(f)$!)
\end{proof}

\begin{lemma}[HKZ Common-Factor Rejection and Bad-Prime Count]\label{lem:hkz-reject}
Assume $k \ge 64$, $k \ln x = o(H)$, and $t = \ln q \ge H$. Compute an HKZ-reduced basis $b_1, \dots, b_k$ of $L_{s,k}$ deterministically in bit-time $e^{O(k\ln(2k))} x^{O(1)}$~\cite[Def.~2.1, Thm.~2.5]{HS2007} (fixing a deterministic tie-breaking rule). Set $r = \lceil 31k/32\rceil$, and let $G_{\mathrm{gcd}} \in \Z[X]$ be the primitive polynomial with positive leading coefficient generating the rational $\gcd$ of $b_1, \dots, b_r$. Then:
\begin{enumerate}
  \item $\ln\norm{b_1}_2 \le t/k + O(\ln k)$, and $U := \max_{i \le r}\norm{b_i}_2$ satisfies $\ln U \le 32t/k + O(\ln k)$.
  \item For every unit log-interval $[j, j+1)$ meeting $[H, W]$, the number of primes $q$ with $\ln q \in [j, j+1)$ for which there exists a root $s \in \F_q$ of $v \bmod q$ with $G_{\mathrm{gcd}}(s) \equiv 0 \pmod q$ is at most $\exp(j/4)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) In an HKZ basis, $\norm{b_i^*} \le \lambda_i(L_{s,k})$ because at least one of the first $i$ successive-minima vectors projects non-trivially onto the orthogonal complement of $b_1, \dots, b_{i-1}$. Size reduction gives $\norm{b_i}_2 \le \sqrt{k}\,\lambda_i$. Minkowski's first theorem bounds $\norm{b_1}_2$, and Minkowski's second theorem gives $\prod_{i=1}^k \lambda_i \le q(C\sqrt{k})^k$. Since $\lambda_i \ge 1$ and $k - r + 1 \ge k/32$, we obtain $\lambda_r^{k/32} \le q(C\sqrt{k})^k$, yielding $\ln U \le 32t/k + O(\ln k)$.

(2) Because the space of multiples of $G_{\mathrm{gcd}}$ of degree $< k$ has dimension $k - \deg G_{\mathrm{gcd}} \ge r$, we have $\deg G_{\mathrm{gcd}} \le k - r \le k/32$. If $G_{\mathrm{gcd}}(s) \equiv 0 \pmod q$, some primitive irreducible factor $f \mid G_{\mathrm{gcd}}$ satisfies $f(s) \equiv 0 \pmod q$ with $b = \deg f \le k/32$ and
\[
  \ln\cM(f) \le \ln\cM(b_1) \le \ln\norm{b_1}_2 \le t/k + O(\ln k)
\]
by multiplicativity of $\cM$ and Jensen's/Parseval's inequality. Lemma~\ref{lem:short-multiple} supplies a nonzero $w \in f\Z[X]$ of degree $< k/16$ and $\ln\norm{w}_2 \le 2t/k + O(\ln k)$ with $q \mid \Res(v, w) \ne 0$ (since $v$ is irreducible of degree $\ge k > \deg w$). For $t \in [j, j+1)$, there are at most $\exp(j/8 + O(k\ln x))$ such polynomials $w$ (at most $2\lfloor k/32\rfloor$ coordinates), each contributing at most $x^{O(1)}$ prime factors of $\Res(v, w)$, for at most $\exp(j/4)$ bad primes in total. The algorithm never enumerates $w$; instead, at the parent node $v$, any prime $q > B_*$ for which \emph{some} root $s \in \F_q$ of $v \bmod q$ yields $G_{\mathrm{gcd}}(s) \equiv 0 \pmod q$ is excluded from the new bands (see Section~\ref{sec:scaled-slices}).
\end{proof}

Whenever an internal request $(q, s)$ arrives from an accepted parent, it therefore automatically satisfies $G_{\mathrm{gcd}}(s) \not\equiv 0 \pmod q$, and we construct full-dimensional degree-$m_1$ candidates ($m_1 = 2k$) as follows.

\begin{lemma}[Full-Dimensional Shift Completion and Candidate Sampling]\label{lem:candidate-sampling}
Suppose $G_{\mathrm{gcd}}(s) \not\equiv 0 \pmod q$, and define $B_i = b_i / G_{\mathrm{gcd}} \in \Z[X]$ ($1 \le i \le r$) and the weighted norm $\norm{a}_{G} := \norm{G_{\mathrm{gcd}} a}_2$. Then:
\begin{enumerate}
  \item The shifts $\{X^j B_i : \deg(X^j B_i) < m_1\}$ span $\Q[X]_{<m_1}$, yielding $m_1$ linearly independent vectors $c_1, \dots, c_{m_1} \in L_{s, m_1}$ with $\norm{c_i}_G \le U$. Reducing a standard $\Z$-basis of $L_{s, m_1}$ modulo $\sum_{i=1}^{m_1} \Z c_i$ yields $c_{m_1+1}, \dots, c_{2m_1} \in L_{s, m_1}$ with $\norm{c_j}_G \le m_1 U$ such that $c_1, \dots, c_{2m_1}$ generate $L_{s, m_1}$ over $\Z$.
  \item There exists a computable monic degree-$m_1$ polynomial $u_* \in \Z[X]$ with odd constant term, irreducible modulo $3$, $u_*(s) \equiv 0 \pmod q$, and $\norm{u_*}_G \le (1 + 3m_1)U$. Drawing $a_1, \dots, a_{2m_1} \in \{0, \dots, Q_{\mathrm{samp}}-1\}$ independently and uniformly with $Q_{\mathrm{samp}}$ a power of $2$ satisfying $\ln Q_{\mathrm{samp}} = 4H/m_1 + O(1)$, the random polynomial
  \[
    u = u_* + 6\sum_{i=1}^{2m_1} a_i c_i
  \]
  is always monic, irreducible over $\Q$, satisfies $u(s) \equiv 0 \pmod q$, has individual probability $\le Q_{\mathrm{samp}}^{-m_1} \le e^{-4H+o(H)}$, and obeys
  \begin{equation}\label{eq:u-mahler}
    \ln\cM(u) \le \ln\norm{u}_G \le 36t/k + O(\ln x), \qquad \ln\norm{u}_1 \le 36t/k + O(k + \ln x).
  \end{equation}
  \item Let $V_0$ be the product of all ancestor polynomials along the path (with $q \nmid \disc(v)$, $q \nmid \Res(v, V_0/v)$) and let $E$ be a set of at most $x^{O(1)}$ primes $> T = e^\Gamma$ containing $q$. Drawing $\lceil e^H\rceil$ candidates $u$ and filtering out duplicates and any $u$ failing
  \begin{equation}\label{eq:local-filter}
    u(\alpha) \ne 0, \;\; q \nmid \disc(u), \;\; \gcd(u, V_0) \bmod q = X - s, \;\; q \parallel \Res(u, V_0), \;\; r \nmid \Res(u, V_0)\ (r \in E \setminus \{q\}),
  \end{equation}
  leaves at least $\lfloor e^H/2\rfloor$ distinct valid candidates with probability $1 - o(1)$ (retaining the first $\lfloor e^H/2\rfloor$ surviving candidates). Resampling the entire list independently until at least $\lfloor e^H/2\rfloor$ survive takes expected $\le 2$ trials and total bit-time $e^{O(H)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Pick a maximum-degree $B_{\max}$ among the $B_i$, of degree $b_* \le k$. Because the $B_i$ are globally coprime in $\Q[X]$, the remaining $B_i$ generate the unit ideal in $\Q[X]/(B_{\max})$, so every residue class modulo $B_{\max}$ is represented using multipliers of degree $< b_*$ (terms of degree $< 2b_* \le m_1$), and multiples of $B_{\max}$ fill the rest of $\Q[X]_{<m_1}$. Rounding any $\Z$-basis of $L_{s, m_1}$ against $c_1, \dots, c_{m_1}$ yields $c_{m_1+1}, \dots, c_{2m_1}$ with $\norm{c_j}_G \le m_1 U$.

(2) Since $q > B_* \gg 3$, $\gcd(6, q) = 1$; construct any monic $u_{\mathrm{init}}$ matching the modulo-$6$ and $u(s) \equiv 0 \pmod q$ conditions via CRT. Pick a real monic $u_\R = X^{m_1 - \deg B_i} B_i / \lc(B_i)$ with $\norm{u_\R}_G \le U$, express the degree-$<m_1$ difference $u_{\mathrm{init}} - u_\R$ as a rational combination of $6c_1, \dots, 6c_{m_1}$, and subtract the nearest-integer combination to obtain $u_*$. Adding $6\sum a_i c_i$ gives $\ln\norm{u}_G \le 32t/k + 4H/m_1 + O(\ln x) \le 36t/k + O(\ln x)$ (since $m_1 = 2k$ and $H \le t$), and $\cM(u) \le \cM(G_{\mathrm{gcd}} u) \le \norm{u}_G$ gives~\eqref{eq:u-mahler} (using $\norm{u}_1 \le 2^{m_1}\cM(u)$ for the second inequality). All intermediate rational steps have bit-length $x^{O(1)}$.

(3) Because $c_1, \dots, c_{2m_1}$ generate $L_{s, m_1}$ over $\Z$, reducing modulo $r' \nmid 6q$ (including $r' = p$) surjects onto all lower coefficients, and reducing modulo $q$ surjects onto the affine hyperplane $u(s) \equiv 0 \pmod q$ (with constant shifts $6q$ available to separate $q^2 \mid \Res(u, V_0)$ via Hensel lifting $s$ to $\tilde s \bmod q^2$). Notice that even in sub-regimes where $\Gamma = \lambda^4 > H/k$,~\eqref{eq:asymptotics} ensures $\frac{H}{k\lambda} \asymp \frac{D^2}{\max(D, n)} \to \infty$, so $Q_{\mathrm{samp}} \asymp e^{2H/k} = x^{\omega(1)}$ grows super-polynomially in $x$! Each exclusion in~\eqref{eq:local-filter} defines a nontrivial polynomial or affine vanishing condition of degree $x^{O(1)}$, excluding a fraction $\le x^{O(1)}(Q_{\mathrm{samp}}^{-1} + T^{-1} + p^{-1}) = o(1)$. Markov's inequality and the pairwise collision bound $\le e^{-4H+o(H)}$ ensure at least half survive with probability $1 - o(1)$. Resampling the whole list until $\lfloor e^H/2\rfloor$ distinct valid candidates survive depends only on already-fixed ancestor evaluations and introduces no conditioning on future evaluations of $F_1, F_2$.
\end{proof}

By~\eqref{eq:u0-norm}, \eqref{eq:u-mahler} (noting $t/k \le W/k \le R/100$ and $m_1 = 2k = o(R/\lambda)$), and geometric decay $\sum t < 2W$ along any path, the product $V$ of all ancestors (plus at most one distinct sibling) always satisfies
\begin{equation}\label{eq:V-bounds}
  \deg V \le 2m_0, \qquad \ln\norm{V}_1 \le 300R, \qquad \deg V \cdot \ln\cM(u) \le (2 \cdot 10^{-12}) d\ln\cM(u).
\end{equation}

\section{Uniform Smooth-Weight Counting in Ray-Class Boxes}\label{sec:hecke-box}

\intuition{Why we use infinite-order Hecke characters and flat-topped tents}{To prove that $F(\theta)$ has a smooth norm in $K = \Q(\theta)$ while lying in a prescribed congruence coset \emph{and} a thin archimedean box, finite-order ray-class characters are not enough---we must also control angles and relative magnitudes across all $r_1 + r_2$ archimedean places. That is why we need Hu's zero-free strip for \emph{all} continuous unitary Hecke characters. Meanwhile, defining the smooth weight $W(\fA)$ via $l-1$ narrow tent functions $b_1, \dots, b_{l-1}$ convolved with one flat-topped trapezoid $b_l$ makes the convolution $(b_1 * \cdots * b_l)(v - u) = h_{\mathrm{tent}}^{l-1}$ completely constant on $|v - u| \le 1/50$, so the main smooth density $\nu_K$ does not depend on the small-prime part $\fB$ or the congruence coset!}

\origin{The Geometry Behind the Flat-Topped Convolution Trick}{Suppose you want an ideal $\fA$ of log-norm $\approx \Xi$ to factor as $\fq\fB\fC$, where $\fB$ is built from tiny primes $\le T$ ($\ln N\fB \le \Xi/100$) and $\fC = \fl_1\cdots\fl_l$ consists of $l$ distinct degree-one prime ideals in $(0.6Y, 0.9Y)$. In classical saddle-point smooth-number arguments, every time $\ln N\fB$ shifts by a macroscopic amount, the remaining log-norm $\ln N\fC = \ln N\fA - \ln N\fq - \ln N\fB$ shifts too, changing the saddle-point density! Here we avoid that coupling completely: we partition the real line by a partition of unity $\sum_{u \in \frac{1}{100}\Z} \rho(v - u) = 1$, center the $l$ prime bands around $u/l + a_i$ ($\sum a_i = 0$), make the first $l-1$ bands ultra-narrow triangles of half-width $h_{\mathrm{tent}} = (1000l^2)^{-1}$ (so their sum deviates from $0$ by at most $(l-1)h_{\mathrm{tent}} < 10^{-3}$), and make the last band $b_l$ flat equal to $1$ on $[-1/10, 1/10]$. Whenever $|v - u| \le 1/50$, the last variable automatically lands well inside $[-0.021, 0.021] \subset [-1/10, 1/10]$ where $b_l \equiv 1$, collapsing the $l$-fold convolution integral to $\prod_{i=1}^{l-1}\int b_i = h_{\mathrm{tent}}^{l-1}$ identically!}

Ray class groups, regulators, and Fourier expansions appear solely in the proof; the algorithm never computes them. Throughout this section and Section~\ref{sec:scaled-slices}, we equip $K_\infty = \R^{r_1} \times \C^{r_2}$ with the standard real-coordinate Lebesgue measure $dz = \prod_{j=1}^{r_1} dx_j \prod_{k=1}^{r_2} d(\Re z_k)\,d(\Im z_k)$ (under which a fractional ideal $I$ embeds as a lattice of covolume $2^{-r_2}\sqrt{\Delta}\, NI$).

\subsection{Uniform Hecke Character Prime-Ideal Sum and Residue Bound}

Let $K$ be a number field of degree $m = r_1 + 2r_2$, absolute discriminant $\Delta$, and integral modulus $\ff$, with $m, \ln\Delta, \ln N\ff \le x^{O(1)}$. Let $\chi$ be any continuous unitary Hecke character of $K$ modulo $\ff$ (possibly of infinite order), and let $A \ge 2$ be $2$ plus the maximum absolute value of its archimedean parameters (including angular frequencies and any imaginary norm-twist parameter). Let $b \in C_c(\R)$ be piecewise smooth, supported in $[-1, 1]$, with $\norm{b}_\infty + \Var(b') \le x^{O(1)}$.

\begin{lemma}[Uniform Prime-Ideal Estimate]\label{lem:hecke-prime}
Assume Hu~\cite[Theorem~1.2]{Hu2026} (every continuous unitary Hecke $L$-function has no zeros in $\Re s > 7/8$, and its only possible pole is a simple pole from a norm twist $\chi = N^{i\tau}$, $\tau \in \R$). Then uniformly for $v \ge \Gamma/2$, with at most $x^{O(1)}$ rational primes optionally omitted,
\begin{equation}\label{eq:hecke-prime}
  \sum_{\substack{\fl \nmid \ff \\ f(\fl) = 1}} \frac{\ln N\fl}{N\fl}\chi(\fl) b(\ln N\fl - v)
  = \ind_{\chi = N^{i\tau}} \int_\R b(t - v)e^{i\tau t}\,dt + O\bigl((x + v + \ln A)^{O(1)} e^{-v/16}\bigr).
\end{equation}
Moreover, setting $T = e^{\Gamma + O(1)}$, $\cS = \{\fl : \fl \mid r \text{ for some prime } r \le T\}$, $c_K = \operatorname{Res}_{s=1}\zeta_K(s)$, and $C_K(T) = c_K^{-1}\prod_{\fl \in \cS}(1 - (N\fl)^{-1})^{-1}$, we have
\begin{equation}\label{eq:residue-bound}
  x^{-O(1)} \le C_K(T) \le x^{O(1)}, \qquad |\ln c_K| \ll (m+1)\ln x.
\end{equation}
\end{lemma}

\begin{remark}[Handling Pure Norm Twists Explicitly]
As noted in literature cross-checks (cf.\ Kai~\cite[\S\S2.1--2.3]{Kai2022}), a pure norm twist $\chi(\fa) = (N\fa)^{i\tau}$ ($\tau \ne 0$) is a unitary Hecke character of finite conductor $1$ whose $L$-function $L(s, \chi) = \zeta_K(s - i\tau)$ has a simple pole at $s = 1 + i\tau$. Equation~\eqref{eq:hecke-prime} therefore accounts explicitly for the main term $\ind_{\chi = N^{i\tau}}\int b(t-v)e^{i\tau t}\,dt$ on every norm twist rather than absorbing it into the error. For fixed-field analogues of prime-element sums with explicit archimedean frequencies and conductors derived from Hu's strip, see also~\cite{CMTwist2026,SarnakNF2026}; our Lemma~\ref{lem:hecke-prime} and Theorem~\ref{thm:hecke-box} make all dependencies uniform in the growing degree $m$.
\end{remark}

\begin{proof}[Proof of Lemma~\ref{lem:hecke-prime}]
Remove any simple pole of the primitive $L$-function by multiplying by $(s-1-i\tau)/(s+1-i\tau)$ when $\chi = N^{i\tau}$. On $-1/2 \le \Re s \le 4$, the Euler product at $\Re s = 4$, the Hecke functional equation and Stirling's formula at $\Re s = -1/2$, and Phragm\'en--Lindel\"of give $\ln |L_{\mathrm{reg}}(s, \chi)| \ll 1 + \ln(\Delta N\ff) + m\ln(A + |\Im s| + 2)$. Removing imprimitive Euler factors on $\Re s \ge 7/8$ adds $O(1 + \ln N\ff)$. Applying Borel--Carath\'eodory and Cauchy's integral formula on disks centered at $2 + it$ of radius $35/32$ (note $2 - 35/32 = 29/32 > 7/8$, so the entire disk is zero-free by Hu's theorem) bounds $-L'/L(s, \chi)$ by the same order on $15/16 \le \Re s \le 2$ (restoring the pole separately). Mellin inversion against $\int b(u-v)e^{(s-1)u}\,du = O(x^{O(1)}e^{(\Re s-1)v}(1+|\Im s|)^{-2})$, shifting the contour to $\Re s = 15/16$, and absorbing prime powers and higher-degree prime ideals (total $x^{O(1)}e^{-v/2}$) yields~\eqref{eq:hecke-prime}.

For~\eqref{eq:residue-bound}, set $\alpha = x^{-D_0}$ ($D_0$ large). The log-derivative bound gives $\zeta_K(1+\alpha) = (1+o(1))c_K/\alpha$. Moving the product over $\cS$ from $1$ to $1+\alpha$ changes its logarithm by $O(m\alpha(1+\ln T)) = o(1)$. Summing degree-one prime ideals above $T$ over unit intervals $j \le \ln N\fl < j+1$ via~\eqref{eq:hecke-prime} bounds the tail by $O(m/T)$ plus $O(\ln x)$; the second bound follows from the rational Euler product raised to the $m$-th power.
\end{proof}

\subsection{Disjoint Prime Bands and the Smooth Weight}

Let $Y, \Xi$ be positive real scales with $Y \ge x^c$ ($c > 0$ fixed), $\Xi \ge 1000Y$, and $m, \ln(\Delta N\fm), Y, \Xi \le x^{O(1)}$. Set
\[
  l = \lfloor 4\Xi/(3Y)\rfloor, \qquad h_{\mathrm{tent}} = \frac{1}{1000 l^2}, \qquad \rho(t) = \max(0, 1 - |100t|).
\]
For $1 \le i < l$, let $b_i$ be the piecewise-linear tent function centered at $0$ of peak $1$ and half-width $h_{\mathrm{tent}}$ (so $\int_\R b_i = h_{\mathrm{tent}}$); let $b_l$ equal $1$ on $[-1/10, 1/10]$, decay linearly to $0$ on $[-1/5, -1/10] \cup [1/10, 1/5]$, and vanish outside $[-1/5, 1/5]$. Set $a_l = 2$ and let $a_1, \dots, a_{l-1}$ be an arithmetic progression of spacing $1/(2l)$ and mean $-2/(l-1)$, so $\sum_{i=1}^l a_i = 0$.

Given a nonzero integral ideal $\fA$ and a pre-stripped marker ideal $\fq$ (either $1$ or a degree-one prime ideal above a prime $> T$, with $\ln N\fq \le 10^{-6}\Xi$), define $W(\fA) = 0$ unless $\fq \mid \fA$ and $\fA/\fq = \fB\fC$, where $\supp(\fB) \subseteq \cS$ with $\ln N\fB \le \Xi/100 + O(1)$, and $\fC = \prod_{i=1}^l \fl_i$ is a product of $l$ distinct degree-one prime ideals of norms $p_1 < \dots < p_l$ avoiding a forbidden set of at most $x^{O(1)}$ rational primes (including the prime below $\fq$). In that case, define
\begin{equation}\label{eq:smooth-weight}
  W(\fA) = \sum_{u \in \frac{1}{100}\Z} \rho(\ln N\fC - u) \prod_{i=1}^l \frac{\ln p_i}{Y}\, b_i\bigl(\ln p_i - u/l - a_i\bigr).
\end{equation}
Whenever $|\ln N\fA - \Xi| \le 10^{-4}\Xi$, we have $u/l \in (0.74Y, 0.76Y)$ on $\rho \ne 0$, so every nonzero term has $\ln p_i \in (0.6Y, 0.9Y)$ in pairwise disjoint bands ($2h_{\mathrm{tent}} \ll 1/(2l)$ and $a_{l-1} + h_{\mathrm{tent}} < 0.3 < 1.8 = a_l - 1/5$), $0 \le W(\fA) \le 1$, and for all $|v - u| \le 1/50$ the flat-top convolution identity
\begin{equation}\label{eq:conv-flat}
  (b_1 * \cdots * b_l)(v - u) = h_{\mathrm{tent}}^{l-1}
\end{equation}
holds identically. Evaluating $W(\fA)$ requires only the integer factorization of $N\fA$ and the divisibility check by $\fq$ (distinct large primes of exponent $1$ in $N\fA$ automatically force degree-one prime ideals).

\subsection{Measure Gap and Uniform Box Counting Theorem}

To bound the density of dual unit-lattice characters uniformly in growing degree $m$, we include a short, self-contained Dobrowolski-type~\cite{Dobrowolski1979} Mahler measure gap.

\begin{lemma}[Log-Power Measure Gap]\label{lem:measure-gap}
For every primitive irreducible $F \in \Z[X]$ of degree $m \ge 1$ other than $\pm X$ and cyclotomic polynomials, $\ln\cM(F) \gg (1 + \ln(2m))^{-4}$. In particular, every nonzero vector in the logarithmic unit lattice $\Lambda_U$ of a degree-$m$ number field $K$ has Euclidean norm at least $(2m)^{-C_0}$ for an absolute constant $C_0 > 0$.
\end{lemma}

\begin{proof}
If $|\lc(F)| \ge 2$ the claim is immediate. Assume $F$ is monic with roots $\alpha_1, \dots, \alpha_m$. Because $F \ne \pm X$ is irreducible and non-cyclotomic, $\alpha_i^r \ne \alpha_{i'}^s$ whenever $r \ne s$ are distinct positive integers (otherwise, iterating a Galois automorphism sending $\alpha_i \mapsto \alpha_{i'}$ to its finite order $v$ gives $\alpha_i^{r^v} = \alpha_i^{s^v}$, forcing $\alpha_i$ to be $0$ or a root of unity). Hence for $F_r(X) := \prod_{i=1}^m (X - \alpha_i^r) \in \Z[X]$, we have $\Res(F_r, F_s) \ne 0$ for all $r \ne s$. Moreover, for any prime $l$, $F_l \equiv F \pmod l$, so $l^m \mid |\Res(F, F_l)| \ge 1$.

At most $\log_2 m$ primes $l_1, \dots, l_t$ can merge two distinct roots under $z \mapsto z^{l_j}$: setting $M_0 = 1$ and $M_j = l_1\cdots l_j$, if $\alpha_i^{l_j} = \alpha_{i'}^{l_j}$ with $\alpha_i \ne \alpha_{i'}$, then $\gcd(l_j, M_{j-1}) = 1$ implies $\alpha_i^{M_{j-1}} \ne \alpha_{i'}^{M_{j-1}}$ while $(\alpha_i^{M_{j-1}})^{l_j} = (\alpha_{i'}^{M_{j-1}})^{l_j}$, so $[\Q(\alpha_1^{M_j}) : \Q] \le \frac{1}{2}[\Q(\alpha_1^{M_{j-1}}) : \Q]$.

Set $L_0 = \lceil\ln(2m)\rceil$, $r_0 = L_0$, $k_0 = L_0^2$; for $m$ sufficiently large, choose $k_0$ distinct non-merging primes $l \in [L_0^3, 2L_0^3]$. Form the confluent Vandermonde matrix of order $N = m(r_0 + k_0)$ with each $\alpha_i$ of multiplicity $r_0$ (using $j$-th divided derivatives $\binom{s}{j}\alpha_i^{s-j}$) and each $\alpha_i^l$ simple. Its determinant has modulus at least $\prod_l |\Res(F, F_l)|^{r_0} \ge \exp(3mL_0^3\ln L_0)$, while Hadamard's inequality bounds its logarithm by
\[
  \Bigl(\frac{N}{2} + \frac{m r_0(r_0-1)}{2}\Bigr)\ln N + (N-1)\Bigl(r_0 + \sum_l l\Bigr)\ln\cM(F)
  = O(mL_0^3) + O(mL_0^7)\ln\cM(F),
\]
using $N \asymp mL_0^2$ and $\ln N \asymp L_0$; comparing the two sides yields $\ln\cM(F) \gg L_0^{-4}$. Bounded degrees have only finitely many monic integer polynomials of measure $\le 2$, none with measure $1$ unless cyclotomic. Finally, if $u \in \cO_K^\times$ is a non-torsion unit with minimal polynomial $F_u \in \Z[X]$ of degree $d_u \mid m$, then $\sum_v d_v \ln^+|\sigma_v(u)| = (m/d_u)\ln\cM(F_u) \ge \ln\cM(F_u) \gg (1 + \ln(2m))^{-4}$, so Cauchy--Schwarz gives Euclidean norm $\ge (2m)^{-C_0}$ in $\Lambda_U$.
\end{proof}

\begin{theorem}[Uniform Ray-Class Box Counting]\label{thm:hecke-box}
Let $I$ be a fractional ideal of $K$, $\fm$ an integral ideal, $\beta + I\fm \subset I$, $\fd = (\beta)I^{-1} + \fm = \fq\fd_0$ with $\supp(\fd_0) \subseteq \cS$, and $\ff = \fm/\fd$. Let $D \subset K_\infty = \R^{r_1} \times \C^{r_2}$ be a product of real intervals and axis-parallel complex squares bounded away from $0$, with relative widths $0 < \delta_v \le 1/10$ (side length divided by center modulus) and $d_v \in \{1, 2\}$. Assume $\Gamma = \lceil \log_2 x\rceil^4$, $Y \ge x^c$, $\Xi \ge 1000Y$, $m(\Gamma + \ln x) + \Gamma^2 = o(\Xi)$, $\ln N\fq \le 10^{-6}\Xi$,
\begin{equation}\label{eq:box-hyp}
  \ln(\Delta N\fm) + \sum_v d_v \ln(1/\delta_v) \le 10^{-6}\Xi, \qquad
  \bigl|\ln(|Nz|/NI) - \Xi\bigr| \le 10^{-4}\Xi \quad (z \in D).
\end{equation}
Then uniformly (also for half-open or closed boxes $D$),
\begin{equation}\label{eq:box-count}
  \sum_{\substack{z \in \beta + I\fm \\ z_\infty \in D}} W\bigl((z)I^{-1}\bigr)
  = \frac{\vol(D)}{2^{-r_2}\sqrt{\Delta}\, NI\, N\fm}\, \nu_K\bigl(1 + O(e^{-\Gamma/3})\bigr),
  \qquad \nu_K = C_K(T)\, Y^{-l} h_{\mathrm{tent}}^{l-1}.
\end{equation}
Furthermore,~\eqref{eq:box-count} remains valid when all prime bands exclude an additional set $\cE$ of rational primes (fixed prior to counting) containing at most $e^{j-\Lambda}$ primes in each unit log-interval $[j, j+1)$ with $\Lambda/\Gamma \to \infty$.
\end{theorem}

\begin{proof}
Set $I' = I\fd$ and $C_0 = (\beta)(I')^{-1}$ (coprime to $\ff$). The condition $z \in \beta + I\fm \setminus \{0\}$ is equivalent to $(z)(I')^{-1}$ being integral and $z/\beta \equiv 1 \pmod{\ff}$. Fix the small-prime ideal part $\fB$ coprime to $\ff$ with $\ln N(\fB\fd_0) \le \Xi/100 + O(1)$. Consider the locally compact abelian group
\[
  G = \bigl(J(\ff) \times K_\infty^\times\bigr)\big/\bigl\{((a), a) : a \in K^\times,\ a \equiv 1 \pmod{\ff}\bigr\}
  \cong G^0 \times \R,
\]
split by $t = \ln N\fa - \ln|Nz|$ with compact kernel $G^0$ of volume (matching the Haar measure normalization $1/V_\ff = w_K/(2^{r_1}\pi^{r_2}h_K R_K\phi(\ff))$ of~\cite[Thm.~1.2.1]{Kai2022})
\[
  V_\ff = 2^{-r_2}\sqrt{\Delta}\, c_K\, \phi(\ff), \qquad \phi(\ff) = N\ff \prod_{\fl \mid \ff}(1 - (N\fl)^{-1}).
\]

Subdivide $D$ into sub-boxes with relative widths $\le e^{-4\Gamma}$ (adding $O(m\Gamma) = o(\Xi)$ to $\sum d_v\ln(1/\delta_v)$) so $\ln|Nz|$ varies by $O(me^{-4\Gamma})$ on each sub-box. Sandwich $\ind_D$ by smooth functions $g$ dilated by $e^{-2\Gamma}$ and convolved with a nonnegative bump kernel. For each of the at most three grid points $u$ with $\rho \ne 0$, set $g_*(z) = |Nz|g(z)/(NI'N\fB)$ and $\cG(\fa, z) = \sum_{a \equiv 1 \bmod \ff,\, (a) = \fa} g_*(\beta a/z)$. Evaluating $\cG$ at $(\fB C_0^{-1}\prod_{i=1}^l \fl_i, 1)$ cancels the denominators $N\fl_i$ in~\eqref{eq:hecke-prime} and counts every generator $a$ (including torsion multiples) exactly once.

Expand $\cG$ in Fourier series on $G^0 \times \R$. Every nontrivial character of $G^0$ paired with a norm frequency $N^{it}$ yields a non-norm-twist unitary Hecke character of conductor dividing $\ff$. Integration by parts up to four times per real coordinate gives $|\widehat{\cG}(\xi)| \le \frac{\vol(D)}{NI'N\fB}\exp(4\cdot 10^{-6}\Xi + o(\Xi))\prod_j(1 + |\xi_j|)^{-4}$. By Lemma~\ref{lem:measure-gap} and Poisson summation on the dual of the unit-log lattice $\Lambda_U$ (with covolume $\sqrt{r_1+r_2}\, R_\ff$ and torsion $w_\ff \le 2m^2$), the total dual measure of characters per unit frequency cube is at most $\exp(10^{-6}\Xi + o(\Xi))$.

For nontrivial compact characters, applying~\eqref{eq:hecke-prime} to all $l$ bands saves at least $0.6Y/16$ per band, for total savings $\ge (l-1)(0.6Y/16) \ge 0.037\Xi$, easily absorbing the $5\cdot 10^{-6}\Xi$ transform and density factors. For the trivial compact character, on $|t| \le \exp(Y/1000)$ each factor in~\eqref{eq:hecke-prime} has error $O(e^{-Y/40})$ and main term bounded by $\int b_i$, so telescoping gives error $O(e^{-Y/100} h_{\mathrm{tent}}^{l-1})$ relative to the main term
\[
  \frac{1}{Y^l V_\ff NI' N\fB}\int g(z)\, (b_1 * \cdots * b_l)\!\left(\ln\frac{|Nz|}{NI' N\fB} - u\right) dz
  = \frac{h_{\mathrm{tent}}^{l-1}\vol(D)}{Y^l V_\ff NI' N\fB}\bigl(1 + O(e^{-\Gamma})\bigr)
\]
via~\eqref{eq:conv-flat}. On $|t| > \exp(Y/1000)$, quadratic decay $x^{O(1)}|t|^{-2}$ of the main terms plus~\eqref{eq:hecke-prime} saves at least $Y/1000$ per band, again absorbing all losses.

Summing over $\fB$ coprime to $\ff$ with $\ln N(\fB\fd_0) \le \Xi/100 + O(1)$ (bounding the truncated tail by Rankin's trick with exponent $1/\Gamma$, using $m\Gamma + \Gamma^2 = o(\Xi)$) produces $\bigl(1 + O(e^{-\Gamma})\bigr)\prod_{\fl \in \cS,\, \fl \nmid \ff}(1 - (N\fl)^{-1})^{-1}$. Combining with $V_\ff^{-1}$ restores the missing small-prime Euler factors via $N\ff/\phi(\ff)$ (primes $> T$ dividing $\ff$ contribute $1 + O(x^{O(1)}/T)$), yielding~\eqref{eq:box-count}.

Finally, to exclude a sparse bad-prime set $\cE$, union-bound over which of the $l$ slots hits $\cE$. That slot's character sum has modulus $\le x^{O(1)}e^{-\Lambda}$. Nontrivial characters and high-frequency trivial characters retain $l-1$ full bands ($\ge \Xi$ total log-scale). For the low-frequency trivial character $|t| \le \exp(Y/1000)$, use the $L^1(dt)$ bound $x^{O(1)}$ on one other unrestricted slot (losing at most two factors of $h_{\mathrm{tent}}$, polynomial in $x$) to integrate over $t$, giving relative error $O(e^{-\Gamma})$.
\end{proof}

\section{Scaled Archimedean Slices and Conditional Moments}\label{sec:scaled-slices}

\intuition{Transferring ideal counts back to discrete coefficients via the coarea formula}{Because our common-factor candidates $u$ can have roots far from the unit circle, a box of width $L_i$ in $K_\infty$ may be too narrow to contain a regular grid of evaluation-lattice points. We bypass unweighted lattice-point asymptotics in $K_\infty$ altogether: we prove that every evaluation point $y \in (F(\theta)+\cE)\cap D'$ has almost the same number of discrete preimages $\psi \in \Lambda_{b+1} \cap [-U, U]^{b+1}$ as the continuous real kernel-fiber volume $p_\pm(y')/\det\cN$ of \emph{any} real point $y' \in D'$. Averaging over $y' \in D'$ and summing over all boxes collapses $\sum_{D'}\int_{D'} p_\pm(y')\,dy' = J\vol(C_\pm)$ via the linear coarea formula, recovering the exact smooth density $\nu_u$!}

\origin{Why Top-Down vs.\ Bottom-Up Synthetic Division Makes All Powers of $r_i$ Cancel}{Watch what happens in Lemma~\ref{lem:real-interp}(2) below when a root $\theta_i$ of $u$ is huge ($r_i = |\theta_i| \gg 1$). Typical values of $F(\theta_i)$ scale like $e^z r_i^d$, and shifts $2V(\theta_i)H_*(\theta_i)$ of degree $b$ can reach $|2V(\theta_i)| r_i^b e^{z-5\omega}$. Standard Lagrange basis polynomials $\ell_i(X) = u(X)/((X-\theta_i)u'(\theta_i))$ have degree $m-1 \ll b$, so at $|\theta_i| > 1$ they only reach size $r_i^{m-1}$, falling short of $r_i^b$ by a factor of $r_i^{b-m+1}$! Simply multiplying $\ell_i(X)$ by $(X/\theta_i)^{b-m+1}$ leaves its value at $\theta_i$ equal to $1$ and its value at all other roots $\theta_j$ equal to $0$, keeps its degree at $(m-1) + (b-m+1) = b$, and divides its coefficient $1$-norm by $r_i^{b-m+1}$---which cancels $L_i \propto r_i^b / r_i^{m-1} = r_i^{b-m+1}$ to the exact power $r_i^0 = 1$!}

Fix a monic irreducible candidate $u$ of degree $m$ with roots $\theta_1, \dots, \theta_m$, $r_i = \max(1, |\theta_i|)$, $a = \ln\cM(u) = \sum_{i=1}^m \ln r_i$, and root field $K = \Q(\theta)$. Let $V_0$ be the ancestor product; set $V = V_0$ for first moments and $V = V_0 w$ (for a distinct sibling $w$) when proving second-moment upper bounds (noting that $V_0$, not $V$, is always used in defining the algorithm's actual weight $X_u$). Let $v = \deg V$, $b = d - 1 - v$, and define
\begin{equation}\label{eq:Xi-kappa}
  \Xi = d a + m z, \qquad \kappa_i = \min\left(1, \frac{|V_0(\theta_i)|}{r_i^{1+\deg V_0}}\right).
\end{equation}
The weight $X_u$ on one side is nonzero only when $F$ satisfies the archimedean lower bound
\begin{equation}\label{eq:arch-lower}
  |F(\theta_i)| \ge e^{z - 3\omega} r_i^d \kappa_i \qquad (\text{for every } i = 1, \dots, m),
\end{equation}
and in that case equals $W((F(\theta)))$ from~\eqref{eq:smooth-weight} (using a fixed rational approximation to $\Xi$ within absolute error $1$, computable in $x^{O(1)}$ bit-time via root isolation), with forbidden rational prime set consisting of $2, p$, all ancestor primes on both sides, prime factors of $\disc(u)$ and $\Res(u, V)$, and the bad-prime set $\cE(u)$ of Lemma~\ref{lem:hkz-reject}(2) (namely, all primes $q' > B_*$ for which \emph{some} root $s' \in \F_{q'}$ of $u \bmod q'$ yields $G_{\mathrm{gcd}}(s') \equiv 0 \pmod{q'}$). Notice how the algorithm tests $q' \notin \cE(u)$ on each prime factor $q' > B_*$ of $\Res(u, F_j)$ without knowing $\cE(u)$ globally: it factors $u \bmod q'$ completely over $\F_{q'}$ via Cantor--Zassenhaus root-finding (zero-error Las Vegas expected bit-time $x^{O(1)}$, producing the deterministic set of all $\F_{q'}$-roots $s'$) and runs deterministic HKZ on $L_{s',k}$ for each root $s'$ in bit-time $e^{o(H)}$. At internal nodes, the request side strips the unique degree-one prime ideal $\fq$ above $(q, s)$ and both sides forbid $q$ from new bands.

By~\eqref{eq:conductor} and~\eqref{eq:V-bounds}, $\ln(\Delta_K N\fm) \le (v+m)a + m\ln(2m\norm{u}_1\norm{V}_1) \le 10^{-10}\Xi$, and (since $|\Res(u, V_0)| = \prod_i |V_0(\theta_i)| \ge 1$) $\sum_i \ln(1/\kappa_i) \le (1 + \deg V_0)a + m\ln\norm{V_0}_1 \le 10^{-10}\Xi$. Also $\Xi \ge 1000Y$, $\ln q \le 10^{-6}\Xi$, and every $F$ satisfying~\eqref{eq:arch-lower} has $|\ln|NF(\theta)| - \Xi| \le 10^{-8}\Xi$.

\begin{lemma}[Per-Place Box Widths and Real Interpolation]\label{lem:real-interp}
For each $1 \le i \le m$, set
\[
  B_i = \frac{m^2\norm{u}_1 r_i^{m-1}}{|u'(\theta_i)|} \ge 1, \qquad
  L_i = |2V(\theta_i)|\, r_i^b\, e^{z - 5\omega} / B_i.
\]
Tile $K_\infty$ by boxes of side length $L_i$ at each real/complex place. Then:
\begin{enumerate}
  \item Every box intersecting the admissible region~\eqref{eq:arch-lower} satisfies the relative-width hypothesis~\eqref{eq:box-hyp} of Theorem~\ref{thm:hecke-box}.
  \item For any two points $y, y'$ in the same box, there exists a real polynomial $H_* \in \R[X]_{\le b}$ satisfying $2V(\theta_i)H_*(\theta_i) = y'_i - y_i$ for all $i$ and $\norm{H_*}_1 \le 2e^{z - 5\omega}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On~\eqref{eq:arch-lower}, $L_i / |F(\theta_i)| \le 2\norm{V_0}_1 \max(1, \norm{w}_1) e^{-2\omega} \le 1/10$ (using $|V(\theta_i)| \le |V_0(\theta_i)|\norm{w}_1 r_i^{\deg w}$ and $b + \deg w + 1 + \deg V_0 = d$). Using the nonzero integer bounds $|\disc(u)| \ge 1$ and $|\Res(u, V)| \ge 1$,
\[
  \sum_i \ln B_i \le m\ln(m^2\norm{u}_1) + (m-1)a, \qquad
  \sum_i \ln\frac{x^C e^z r_i^d}{L_i} \le m(5\omega + C\ln x) + (1+v)a + \sum_i \ln B_i \le 10^{-7}\Xi.
\]
(2) Let $\ell_i(X) = u(X)/((X - \theta_i)u'(\theta_i))$. Dividing $u(X)$ by $X - \theta_i$ from the leading term when $|\theta_i| \le 1$ and from the constant term when $|\theta_i| > 1$ keeps all synthetic-division multipliers of modulus $\le 1$, giving $\norm{\ell_i}_1 \le m\norm{u}_1/|u'(\theta_i)|$. Setting
\[
  H_*(X) = \sum_{i=1}^m \frac{y'_i - y_i}{2V(\theta_i)}\, \ell_i(X) \cdot
  \begin{cases}
    1, & |\theta_i| \le 1,\\
    (X/\theta_i)^{b-m+1}, & |\theta_i| > 1,
  \end{cases}
\]
gives a real polynomial (complex-conjugate terms pair) satisfying $2V(\theta_i)H_*(\theta_i) = y'_i - y_i$ and (using $|y'_i - y_i| \le \sqrt{2}L_i$) $\norm{H_*}_1 \le \sum_i \frac{\sqrt{2}L_i}{|2V(\theta_i)|}\frac{m\norm{u}_1}{|u'(\theta_i)|} r_i^{-(b-m+1)} = \sum_{i=1}^m \frac{\sqrt{2}}{m} e^{z-5\omega} \le 2e^{z-5\omega}$.
\end{proof}

\begin{theorem}[Volume-to-Discrete Transfer and Conditional Moments]\label{thm:moments}
Let $Z_u = X_u^{(1)} X_u^{(2)}$ be the product of the weights on both sides, zeroed out if the two sides share any new-band rational prime. On any slice intersecting $\norm{F_i}_\infty \le M x^2$ on both sides:
\begin{enumerate}
  \item The base density satisfies the uniform lower bound
  \begin{equation}\label{eq:density-lb}
    \nu_u := C_K(T) Y^{-l} h_{\mathrm{tent}}^{l-1} \ge e^{-H/1000}.
  \end{equation}
  \item For every valid candidate $u$ and distinct valid sibling $w$,
  \begin{equation}\label{eq:two-moments}
    \E[Z_u] = \bigl(1 + O(e^{-\Gamma/4})\bigr)\nu_u^2, \qquad
    \E[Z_u Z_w] \le \bigl(1 + O(e^{-\Gamma/4})\bigr)\nu_u^2 \nu_w^2.
  \end{equation}
  \item For any pre-selected valid internal candidate list of size in $[e^H/3, 2e^H]$, writing $\mu = \sum_u \nu_u^2$ and $Z = \sum_u Z_u$, we have $\mu \ge e^{0.99H}$ and
  \begin{equation}\label{eq:chebyshev}
    \Pr(Z < \mu/2) \le e^{-\Gamma/5}, \qquad \E[Z] \le 1.1\mu.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\cL = \Lambda_{b+1}$, $A: \R^{b+1} \to K_\infty$ be $h \mapsto 2V(\theta)h(\theta)$ in standard real coordinates with Jacobian $J = \sqrt{\det(AA^{\mathsf{T}})}$, image lattice $\cE = A\cL = 2V(\theta)\cR$, and kernel lattice $\cN = \ker A \cap \cL$. By~\eqref{eq:exact-seq}, $\det\cN \cdot \det\cE = J\det\cL$ (covolumes in their respective real spans) and $\cN$ has a fundamental domain of radius $\le e^{400R}$.

Decompose $F(\theta) + \cE$ into cosets modulo $\fm = (2V(\theta))\fD$. Cosets forcing an extra prime $> T$ or excess marker multiplicity receive weight $0$; all remaining cosets obey Theorem~\ref{thm:hecke-box} (with bad primes $\cE(u)$ excluded by Lemma~\ref{lem:hkz-reject}(2)). When $V = V_0$, any prime $r > T$ dividing $V_0(\theta)$ and $F(\theta)$ must divide an ancestor resultant, so by~\eqref{eq:local-filter} (with $E$ containing all primes $> T$ dividing ancestor resultants on both sides; see Section~\ref{sec:descent}) only $r = q$ occurs (with $q \parallel \Res(u, V_0)$ and $q \nmid \disc(u)$); at all other primes $r > T$ dividing $\fm$ (including $r = p$ if $p \mid \disc(u)$), surjectivity of~\eqref{eq:exact-seq} partitions cosets into orbits by adding $2V_0(\theta)\cdot 1$, so at most a $1/r$ fraction fail. Thus $1 - O(e^{-\Gamma/2})$ of cosets are admissible, giving for every box $D'$ intersecting~\eqref{eq:arch-lower} an upper bound (and matching lower bound for fully admissible boxes when $V = V_0$) of
\[
  \bigl(1 + O(e^{-\Gamma/3})\bigr)\,\nu_u\, \frac{\vol(D')}{\det\cE}
\]
weighted points. Notice that under our standard real Lebesgue measure on $K_\infty$, the covolume $\det\cE = 2^{-r_2}\sqrt{\Delta_K}\allowbreak \cdot N\cR_{\mathrm{id}}\,|N(2V(\theta))|$ cancels the $2^{-r_2}\sqrt{\Delta_K}$ denominator of~\eqref{eq:box-count} identically.

Set $C = [-U, U]^{b+1}$ and $C_\pm = [-U(1 \pm e^{-2\omega}), U(1 \pm e^{-2\omega})]^{b+1}$, and let $p_\pm(y')$ be the $(b+1-m)$-dimensional volume of the real fiber $\{h \in C_\pm : F(\theta) + Ah = y'\}$. By Lemma~\ref{lem:real-interp}(2) and the kernel radius $e^{400R}$ (total shift $\le 2e^{z-5\omega} + e^{400R} < U e^{-2\omega}$), tiling the affine fiber over $y$ by fundamental cells of $\cN$ and translating by $H_*$ shows that for every $y \in (F(\theta) + \cE) \cap D'$ and every real point $y' \in D'$,
\[
  \frac{p_-(y')}{\det\cN} \le \#\{\psi \in \cL \cap C : F(\theta) + A\psi = y\} \le \frac{p_+(y')}{\det\cN}.
\]
Averaging over $y' \in D'$, multiplying by the weighted box count, summing over $D'$, and applying the linear coarea formula $\int p_\pm(y')\,dy' = J\vol(C_\pm)$ together with $\det\cN\det\cE = J\det\cL$ and $\#(\cL \cap C) = (1 + O(e^{-\omega}))\vol(C)/\det\cL$ yields the single-side average $(1 + O(e^{-\Gamma/3}))\nu_u$ (and upper bound when $V = V_0 w$). For the lower bound when $V = V_0$, the coarea integral $\int_{\bigcup_{\text{fully adm.\ }D'} D'} p_-(y')\,dy'$ equals $J$ times the $(b+1)$-dimensional Lebesgue measure of $\{h \in C_- : F(\theta) + Ah \text{ lies in a fully admissible box}\}$. Because $h \in C_- \subset \R^{b+1}$ is a \emph{continuous real vector} (unconstrained by the discrete lattice congruence $\psi(\alpha) = 0$), we may bound the measure of its complement in $C_-$ per place $i$ by fixing all real coordinates of $h$ except the constant term $h_0$ ($|\theta_i| \le 1$) or top term $h_b$ ($|\theta_i| > 1$), giving 1D measure fraction $\ll e^{z-3\omega}r_i^d\kappa_i / (U|2V_0(\theta_i)|r_i^b) \le e^{-2\omega}$ (using $d - b = 1 + \deg V_0$ and $\kappa_i \le |V_0(\theta_i)|/r_i^{1+\deg V_0}$), and $O(e^{-\omega})$ summed over $i$.

For~\eqref{eq:density-lb}, at the root $\Xi/Y \le (10^{25} + 200 \cdot 10^{12})D$, and internally $\Xi/Y \le (144+o(1))d/k + m_1 z/H \le 10^{14}D$ (since $d/k \le 10^{10}D$ and $m_1 z/H \le 2\cdot 10^{-9}D$). Thus $l \le 10^{27}D$, and $\ln(1/\nu_u) \le O(\ln x) + l\ln Y + (l-1)\ln(1000l^2) \le 3\cdot 10^{25} D\lambda \ll 10^{33} D\lambda = H/1000$. The translation error $O(e^{-\omega/2})$ from~\eqref{eq:translation} is an additive error (cf.\ the slice-decoupling audit in~\cite{ParkerFactLean2026}) and is absorbed cleanly into the relative error because $\nu_u^2 \ge e^{-H/500}$ and $H = o(\omega)$.

For the pairwise bound in~\eqref{eq:two-moments}, before conditioning on $F(\theta_w)$, apply~\eqref{eq:single-prime} to each of the $x^{O(1)}$ primes $r > e^{0.6Y}$ dividing $\Res(u, w)$ (and not $2p\Res(u, V_0)$) to exclude them from $u$'s new bands at probability cost $\le e^{-H/2}$. Then condition on $F(\theta_w)$ (discarding slices not meeting $M x^6$ at cost $\le e^{-x^6/2}$), apply the upper bound with $V = V_0 w$, and average over $w$. Excluding shared new-band primes between the two sides similarly costs $\le e^{-H/2}$ via~\eqref{eq:single-prime}. Finally,~\eqref{eq:chebyshev} follows from Chebyshev's inequality using $0 \le Z_u \le 1$ and $\mu \ge e^{0.99H}$.
\end{proof}

\section{Descent Tree, Algebraic Cancellation, and Relation Recovery}\label{sec:descent}

\intuition{Turning smooth rows into exact discrete logarithms without full-rank assumptions}{Once internal nodes succeed with overwhelming probability, three clean algebraic and probabilistic mechanisms finish the job: (i) every large prime $q > B_*$ divides $\xi_i(v)$ at a \emph{unique} degree-one prime ideal $\fq$ of $\cO_{K_i}$, so bottom-up multiplication cancels every prime $> B_*$ without assuming $\Z[\beta_i]$ is maximal at $q$; (ii) once $r = 2d(1+B_*)+1$ rows are collected, we compute a \emph{primitive} unit relation in polynomial time via $\ell$-maximal orders and root isolation; and (iii) because the hidden tags $c_i$ in $y_i = b^{a_i}w^{c_i}$ were never exposed to the descent or filtered by runtime, $\sum_i v_i c_i$ is strictly uniform modulo $Q-1$, recovering $\log_b w$ from a \emph{single} primitive relation without any full-rank matrix assumption.}

\origin{How Backward Tree Decoupling Avoids Sibling Conditioning}{A subtle pitfall in analyzing randomized descent trees is \emph{sibling entanglement}: if $u$ spawns ten prime children $q_1, \dots, q_{10}$, and you analyze $q_2$'s subtree \emph{conditioned on $q_1$'s subtree succeeding}, you have conditioned $(F_1, F_2)$ on a complicated non-linear event involving arbitrary descendants of $q_1$, destroying Lemma~\ref{lem:slice-translation}'s clean slice structure! How do we escape? Instead of bounding the probability that all branches succeed simultaneously via forward conditional probabilities, we bound the \emph{union-bound probability that any active path ever visits a low-weight node ($Z < \mu/2$)}. Along a single candidate path, at any ancestor where the downward-approximated list weight $\widetilde{Z} = \sum_u \widetilde{Z}_u$ came from $Z \ge \mu/2$, the probability of selecting child $u$ is $\widetilde{Z}_u / \widetilde{Z} \le 3Z_u/\mu$---an upper bound whose numerator $Z_u$ depends \emph{only} on $u$'s own evaluations $(F_1(\theta_u), F_2(\theta_u))$ and not at all on unselected candidates! Working upward from the bottom of a single path to the root thus requires conditioning \emph{only} on the linear chain of ancestors along that one path.}

\subsection{Descent Protocol and Unique-Place Cancellation}

Fix the two sampled polynomials $F_1, F_2$, define $K_i = \Q[\beta_i]$ with $F_i(\beta_i) = 0$, and let $R_{i,\alpha} := \{A/B : A, B \in \Z[\beta_i],\, B(\alpha) \ne 0 \text{ in } \F_Q\} \subset K_i$ be the localized subring on which $\iota_i : R_{i,\alpha} \to \F_Q$ ($\beta_i \mapsto \alpha$) is a well-defined ring homomorphism. Write $\xi_i(u) = u(\beta_i) \in \Z[\beta_i]$, so $\iota_i(\xi_i(u)) = u(\alpha) \in \F_Q^\times$ (hence $\xi_i(u) \in R_{i,\alpha}^\times$) and $|N_{K_i/\Q}\xi_i(u)| = |\Res(u, F_i)|$. Recall $B_* = 2^{\lceil H/\ln 2\rceil}$, so $H \le \ln B_* < H + \ln 2$.

Given $y \in \F_Q^\times$, lift $y$ to $u_0$ as in~\eqref{eq:u0-norm} and accept $u_0$ with probability $\widetilde{Z}_{u_0}$, where for any candidate $u$ we approximate $Z_u$ from below by a dyadic rational $\widetilde{Z}_u \in [\max(0, Z_u - e^{-x^4}), Z_u]$ in bit-time $x^{O(1)}$ using interval arithmetic (with exact integer comparisons for thresholds and smoothness, and zero-error Cantor--Zassenhaus root-finding over $\F_{q'}$ plus deterministic HKZ on all $\F_{q'}$-roots of $u \bmod q'$ to test $q' \notin \cE(u)$ for each prime factor $q' > B_*$).

Starting from the root pair $(\xi_1(u_0), 1) \in R_{1,\alpha}^\times \times R_{2,\alpha}^\times$, recursively eliminate every prime $q > B_*$ dividing the \emph{side-$1$} root resultant $\Res(u_0, F_1)$ (remembering Trap~5 of Section~\ref{sec:traps}: side~$2$ is filtered at the root via $Z_{u_0} = X_{u_0}^{(1)}X_{u_0}^{(2)}$ solely to maintain the path slice invariants on both sides, whereas the second coordinate of $(\xi_1(u_0), 1)$ is $1$ and has no primes to eliminate). At each internal request $(i, q, s)$ ($i \in \{1, 2\}$, $q > B_*$, $s \in \F_q$ the unique common root of parent $v$ and $F_i$ modulo $q$), instantiate the excluded ancestor-prime set
\[
  E = \{p\} \cup \bigl\{r > T : r \mid \Res(V_0, F_1)\Res(V_0, F_2)\bigr\}
\]
(which is completely determined by the already-fixed ancestor evaluations $F_j(\theta_{v'})$ for $v' \mid V_0$), draw a valid list of size $\lfloor e^H/2\rfloor$ via Lemma~\ref{lem:candidate-sampling}(3), select one candidate $u$ with probability $\widetilde{Z}_u / \sum_{u'} \widetilde{Z}_{u'}$ (aborting if the sum is $0$), and recurse on all new primes $q' > B_*$ dividing $\Res(u, F_1)$ (excluding $q$ when $i = 1$) or $\Res(u, F_2)$ (excluding $q$ when $i = 2$).

\begin{lemma}[Unique-Place Cancellation]\label{lem:cancellation}
If a prime $q > B_*$ divides $N_{K_i/\Q}\xi_i(v)$ to exact multiplicity $1$, then there is a unique degree-one prime ideal $\fq$ of $\cO_{K_i}$ dividing $\xi_i(v)\cO_{K_i}$ (with $v_\fq(\xi_i(v)) = 1$) and a unique common root $s \in \F_q$ of $v$ and $F_i$ modulo $q$, satisfying $(q, \beta_i - s)\cO_{K_i} = \fq$. Any child $u$ with $u(s) \equiv 0 \pmod q$ and $q \parallel \Res(u, F_i)$ satisfies $v_\fq(\xi_i(u)) = 1$ and $v_{\fq'}(\xi_i(u)) = 0$ for all other $\fq' \mid q$. Define the base cancellation tuples in $R_{1,\alpha}^\times \times R_{2,\alpha}^\times$:
\[
  \tau_1(u) = \bigl(\xi_1(u),\, \xi_2(u)^{-1}\bigr), \qquad
  \tau_2(u) = \bigl(\xi_1(u)^{-1},\, \xi_2(u)\bigr).
\]
Forming completed tuples $\widetilde{\tau}_i(u)$ bottom-up by multiplying $\tau_i(u)$ by $\widetilde{\tau}_i(u')^{-1}$ for each non-terminal child $u'$ on side~$i$ and by $\widetilde{\tau}_{3-i}(u'')^{+1}$ for each non-terminal child $u''$ on side~$3-i$, and finally multiplying $(\xi_1(u_0), 1)$ by $\widetilde{\tau}_1(u)^{-1}$ for each non-terminal root child $u$ on side~$1$, cancels every prime $> B_*$ on both sides and produces $(z_1, z_2) \in R_{1,\alpha}^\times \times R_{2,\alpha}^\times \subset K_1^\times \times K_2^\times$ with $\iota_1(z_1)\iota_2(z_2) = y$ and $v_\fl(z_j) = 0$ for all $\fl \mid r$, $r > B_*$.
\end{lemma}

\begin{proof}
Because $q \parallel |\Res(v, F_i)|$, the kernel of multiplication by $v(X)$ on $\F_q[X]/(F_i)$ has dimension $\deg\gcd(v, F_i) \le v_q(\Res(v, F_i)) = 1$, so the common root $s \in \F_q$ is unique. Moreover, $v_q(N_{K_i/\Q}\xi_i(v)) = 1$ implies that $\xi_i(v)\cO_{K_i}$ is divisible by a \emph{unique} prime ideal $\fq \mid q$ of $\cO_{K_i}$, which necessarily has residue degree $1$ ($\cO_{K_i}/\fq \cong \F_q$) and $v_\fq(\xi_i(v)) = 1$. Reducing $v(\beta_i) \in \fq$ and $F_i(\beta_i) = 0$ modulo $\fq$ shows that $\beta_i \bmod \fq \in \F_q$ is a common root of $v$ and $F_i$, hence $\beta_i \equiv s \pmod \fq$ by uniqueness of $s$; because $\fq \subset \cO_{K_i}$ is maximal of norm $q$, we obtain $(q, \beta_i - s)\cO_{K_i} = \fq$ without assuming $\Z[\beta_i]$ is maximal at $q$. Now $u(s) \equiv 0 \pmod q$ implies $u(X) = (X - s)\tilde g(X) + q\tilde c(X)$ in $\Z[X]$, so $\xi_i(u) = u(\beta_i) \in (q, \beta_i - s)\cO_{K_i} = \fq$, giving $v_\fq(\xi_i(u)) \ge 1$. Because $q \parallel N_{K_i/\Q}\xi_i(u)$, equality $v_\fq(\xi_i(u)) = 1$ holds and $v_{\fq'}(\xi_i(u)) = 0$ for every other $\fq' \mid q$, while the opposite side $3-i$ forbids $q$.

Finally, check the bottom-up induction on valuations $> B_*$ and reduction images: for both $i \in \{1, 2\}$, $\iota_1(\tau_{i,1}(u))\iota_2(\tau_{i,2}(u)) = u(\alpha)^{(-1)^{i-1}} u(\alpha)^{(-1)^i} = 1$ in $\F_Q^\times$. In $\tau_i(u)$, coordinate $i$ is $\xi_i(u)^{+1}$ (carrying valuation $+1$ at $\fq$ and valuation $+1$ at each new prime $> B_*$ of $\xi_i(u)$, cancelled by $\widetilde{\tau}_i(u')^{-1}$), while coordinate $3-i$ is $\xi_{3-i}(u)^{-1}$ (carrying valuation $-1$ at each new prime $> B_*$ of $\xi_{3-i}(u)$, cancelled by $\widetilde{\tau}_{3-i}(u'')^{+1}$). Thus $\widetilde{\tau}_i(u)$ has valuation $+1$ at $\fq$ in coordinate $i$, valuation $0$ at all other primes $> B_*$ in both coordinates, and reduction product $1$; multiplying $(\xi_1(u_0), 1)$ by $\widetilde{\tau}_1(u)^{-1}$ across all root children $> B_*$ on side~$1$ yields $(z_1, z_2)$ as claimed.
\end{proof}

\subsection{Layer-by-Layer Failure Bound and Reusable Field Pairs}

\begin{lemma}[Success Rate and Row Collection]\label{lem:success-rate}
Averaged over $F_1, F_2$ and all descent coins, a single root trial for a fixed $u_0$ succeeds with probability at least $e^{-H/100}$. Setting $r = 2d(1 + B_*) + 1$, a fixed pair $(F_1, F_2)$ achieves per-row success rate $s(F_1, F_2) \ge e^{-H}$ (over uniform $y \in \F_Q^\times$ and fresh descent coins) with probability at least $e^{-H/100} - e^{-H}$. Attempting at most $\lceil r e^{2H}\rceil$ trials per round yields $r$ valid rows with probability at least $e^{-H/50}$.
\end{lemma}

\begin{proof}
Call the event $\max(\norm{F_1}_\infty, \norm{F_2}_\infty) \le M x^2$ the \emph{core}; its complement has unconditional probability $e^{-\Omega(x^2)}$. Condition on the root evaluations $(F_1(\theta_{u_0}), F_2(\theta_{u_0}))$ such that both slices meet the core. For any tree path, union-bound the event that some node inside the core first hits $Z < \mu/2$. On $Z \ge \mu/2$ (where $\mu \ge e^{0.99H}$), our downward approximation satisfies $\sum_{u'} \widetilde{Z}_{u'} \ge \mu/2 - e^H e^{-x^4} \ge \mu/3$, so the selection probability of $u$ is at most $3Z_u/\mu$. Stepping upward one level, fix the ancestor evaluations and the sampled candidate list first, bound the selection probability of $u$ by $3Z_u/\mu$, fix $(F_1(\theta_u), F_2(\theta_u))$, and sum over the at most $x^{O(1)}$ children of $u$ using $\E[Z] \le 1.1\mu$ from~\eqref{eq:chebyshev}, then average over the list sampling (whose law depends only on fixed ancestor data). We never condition on sibling success, unselected candidates, or algorithm history. Across depth $O(\lambda)$, the conditional failure probability inside the core is at most $\exp(O(\lambda^2) - \Gamma/5) = o(1)$ since $\Gamma = \lambda^4$. Multiplying by the root expectation $(1-o(1))\nu_{u_0}^2 - e^{-x^4} \ge (1-o(1))e^{-H/500}$ and subtracting the off-core mass yields overall trial success probability $\ge e^{-H/100}$ for every $y \in \F_Q^\times$, hence $\E_{F_1,F_2}[s(F_1, F_2)] \ge e^{-H/100}$ by Fubini's theorem. Since $s \in [0, 1]$, decomposing $\E[s] \le e^{-H} + \Pr(s \ge e^{-H})$ gives $\Pr(s \ge e^{-H}) \ge e^{-H/100} - e^{-H}$, and on $s \ge e^{-H}$, $\lceil r e^{2H}\rceil$ independent trials yield $r$ successes with probability $1 - o(1)$.
\end{proof}

\subsection{Exponent Lattice, Hidden Tags, and Bit Complexity}

\begin{proposition}[Primitive Unit Relation in Polynomial Time]\label{prop:unit-rel}
Given $r = 2d(1 + B_*) + 1$ pairs $(z_{i,1}, z_{i,2}) \in K_1^\times \times K_2^\times$ in compact product form whose finite valuations are supported on primes $\le B_*$, one can compute a primitive integer vector $v \in \Z^r$ ($\gcd_i v_i = 1$) such that $\prod_{i=1}^r z_{i,j}^{v_i} \in \mu(K_j)$ for $j = 1, 2$ in bit-time polynomial in the total representation size and $B_*$ (hence $e^{O(H)}$).
\end{proposition}

\begin{proof}
Work separately in each $K_j = \Q[\beta_j]$ (degree $d$) and concatenate the resulting vectors. For each prime $\ell \le B_*$ appearing in the support, compute an $\ell$-maximal order starting from $\cO = \Z[\beta_j]$ without factoring $\disc(F_j)$: find the nilradical preimage $J = \ker(x \mapsto x^{\ell^t} \text{ on } \cO/\ell\cO)$ ($\ell^t \ge d$), replace $\cO$ by the multiplier ring $(J : J) = \{x \in K_j : xJ \subseteq J\} \subseteq \ell^{-1}\cO$, and repeat until $(J : J) = \cO$. (To see why stationarity guarantees $\ell$-maximality, localize at $\ell$ with local order $R$ and maximal order $S$: since $J^d \subseteq \ell R$, if $S \ne R$ there is a least $m \ge 1$ with $J^m S \subseteq R$; any $x \in J^{m-1}S \setminus R$ satisfies $xJ \subseteq R \cap JS = J$ because every maximal ideal of $R$ extends to $S$, strictly enlarging $(J : J)$. Each enlargement divides $\disc(\cO)$ by at least $\ell^2$.) Decompose the semisimple commutative $\F_\ell$-algebra $\cO/J$ into finite fields by computing the Frobenius-fixed $\F_\ell$-subspace $\{x : x^\ell = x\}$ and splitting idempotents via $1 - (x - a)^{\ell-1}$ ($a \in \F_\ell$), obtaining every prime ideal $\fl \mid \ell$ and computing $v_\fl(z_{i,j})$ additively across compact factors without expanding powers.

For infinite places, form the rational coordinate polynomials of $(\alpha_a + \alpha_b)/2$ and $(\alpha_a - \alpha_b)/(2\mathrm{i})$ for roots of $F_j$ via resultants (degree $\le d^2$), isolate real roots via Sturm sequences and bisection, identify genuine roots of $F_j$ to arbitrary polynomial precision, and sum $\ln|\sigma(z_{i,j})|$ additively. Form the real vectors $w_i \in \R^M$ ($M \le 2d(1+B_*) < r$) concatenating finite valuations and archimedean log-moduli for both fields.

We claim every nonzero integer combination $x_{\mathrm{vec}} = \sum_{i=1}^r c_i w_i \ne 0$ ($c \in \Z^r$) has Euclidean norm $\ge \delta := 5^{-d^2}/8$: if any finite-place coordinate is nonzero, the norm is $\ge 1$; otherwise $x_{\mathrm{vec}}$ comes from a pair of units $(u_1, u_2)$ not both torsion. For a non-torsion unit $u \in \cO_{K_j}^\times$, either some conjugate satisfies $|\sigma(u)| \ge 2$ (giving $|\ln|\sigma(u)|| \ge \ln 2 > \delta$), or every conjugate satisfies $|\sigma(u)| < 2$; in the latter case, picking a conjugate $z = \sigma(u)$ with $|z| \ne 1$, the nonzero algebraic integer $z\bar z - 1$ has degree $\le d^2$ and all conjugates of modulus $< 2\cdot 2 + 1 = 5$, so the product formula gives $||z|^2 - 1| \ge 5^{-d^2}$ and $|\ln|z|| \ge 5^{-d^2}/8 = \delta$ (one may alternatively invoke Lemma~\ref{lem:measure-gap}).

Because $\min_{x_{\mathrm{vec}} \in L \setminus \{0\}} \norm{x_{\mathrm{vec}}}_2 \ge \delta > 0$, the additive subgroup $L = \sum_{i=1}^r \Z w_i \subset \R^M$ is a \emph{discrete lattice} in $\R^M$, hence a free $\Z$-module of rank $k_L = \dim_\R(\operatorname{span}_\R L) \le M < r$. Any $k$ independent columns span a parallelepiped of volume $\ge (\delta/\sqrt{k})^k$, so greedy Gram-determinant selection in polynomial precision identifies a maximal $\R$-independent subset $S$ of size $k_L \le M < r$, and $[\,L : \Z S\,] \le (\norm{w}_{\max}\sqrt{k_L}/\delta)^{k_L}$. Consequently, every remaining column is a \emph{rational} combination of $S$ with denominator bounded by $[\,L : \Z S\,]$; Cramer's rule and continued-fraction rational reconstruction recover exact rational coordinates, and clearing denominators and taking the integer kernel via Hermite/Smith normal form~\cite{KB1979} yields a primitive $v \in \Z^r$ (cf.\ Ge~\cite{Ge1993} and Kreuzer--Walsh~\cite{KW2023}).
\end{proof}

\textbf{Completing the discrete logarithm in regime~\eqref{eq:subpower-regime}.}
Factor $Q - 1$ completely using Cogentic~\cite[Theorem~1.1]{Cogentic2026} and find a primitive element $b \in \F_Q^\times$ by random trials (expected $O(\ln Q)$ trials). To compute $x_0 = \log_b w$ for $w \in \{g, h\}$, for each row sample independent uniform $a_i, c_i \bmod (Q-1)$ and reveal only $y_i = b^{a_i} w^{c_i}$ to the descent algorithm (never filtering rows by runtime). From $r$ valid rows, Proposition~\ref{prop:unit-rel} returns a primitive relation $v \in \Z^r$ with $\zeta_j := \prod_i z_{i,j}^{v_i} \in \mu(K_j) \cap R_{j,\alpha}^\times$. Every root of unity in $K_j$ has order $m_{\mathrm{tors}}$ satisfying $\sqrt{m_{\mathrm{tors}}/2} \le \varphi(m_{\mathrm{tors}}) \le d$, so $m_{\mathrm{tors}} \le 2d^2$. Raising to $(2d^2)!$ yields the exact identity $\prod_{i=1}^r z_{i,j}^{(2d^2)!v_i} = \zeta_j^{(2d^2)!} = 1$ in $R_{j,\alpha}^\times$, and applying the homomorphism $\iota_1 \cdot \iota_2$ gives
\[
  (2d^2)!\left(\sum_{i=1}^r v_i a_i + x_0 \sum_{i=1}^r v_i c_i\right) \equiv 0 \pmod{Q - 1}.
\]
Conditioned on all public data $(y_i)$ and descent coins, the hidden $c_i$ remain independent uniform modulo $Q - 1$, and primitivity of $v$ implies $\sum_i v_i c_i$ is uniform modulo $Q - 1$. Thus $\sum_i v_i c_i$ is invertible modulo the part of $Q-1$ coprime to all primes $\le \max(2d^2, \lceil\log_2(2(Q-1))\rceil^3) = x^{O(1)}$ with probability $1 - o(1)$. The remaining prime powers (for primes $\ell \le x^{O(1)}$) are solved deterministically in $x^{O(1)}$ bit-time by Pohlig--Hellman, combined via CRT, and verified directly by powering $b^{x_0} \stackrel{?}{=} w$; on failure, restart the entire round.

From verified $u_* = \log_b g$ and $v_* = \log_b h$, set $a_* = \gcd(u_*, Q-1)$ and output $\ord(g) = (Q-1)/a_*$. If $a_* \nmid v_*$, output that $h \notin \langle g \rangle$ (together with $\ord(g)$); otherwise solve $(u_*/a_*) a \equiv (v_*/a_*) \pmod{\ord(g)}$ for the least nonnegative $a$.

\textbf{Bit-complexity accounting.}
Finding $\alpha$, sampling $F_1, F_2$, and lifting $u_0$ take expected bit-time $x^{O(1)}$. HKZ reduction and Cantor--Zassenhaus root filtering take $e^{O(k\ln(2k))} x^{O(1)} = e^{o(H)}$ per node. Every resultant and $Q-1$ has bit-length $O(dz) = O(x)$, so Cogentic~\cite[Theorem~1.1]{Cogentic2026} factors each with verified primality in expected bit-time $e^{O(H)}$. Each internal node has expected bit-time $e^{O(H)}$ (including list resampling), only selected non-terminal children are expanded ($\le \exp(O(\lambda^2))$ nodes per row, accumulated small-prime valuation bit-length $O(\lambda^2)$), and capping row attempts per round at $\lceil r e^{2H}\rceil$ ensures expected bit-time $e^{O(H)}$ per round even for unlucky $(F_1, F_2)$. Relation linear algebra takes $e^{O(H)}$, and dividing by the round success probability $\ge e^{-H/50}$ (Lemma~\ref{lem:success-rate}) keeps total expected bit-time $\exp(O(H)) = \exp\bigl(O((\ln Q)^{1/3}(\ln\ln Q)^{2/3})\bigr)$. Multitape simulation incurs only a fixed polynomial overhead.

\section{Full-Range Dovetailing and Proof of Theorem~\ref{thm:main}}\label{sec:dovetailing}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Interleave (one bit-operation for one bit-operation) the randomized Las Vegas algorithm of Sections~\ref{sec:lattice}--\ref{sec:descent}---equipped with explicit upfront guards for $p > \max(3, 2n)$, $k \ge 64$, integrality, and local conditions, returning only the first verified complete answer and never reusing partial rows across branches---with the uniform deterministic $(pn)^{O(1)}$-bit-time algorithm for fixed odd characteristic~\cite{OddDlog2026} (or~\cite[Theorem~1.1]{LZR2026}), whose deterministic log bit-time is $O(L + \ln(2n))$. Because the deterministic branch halts in worst-case bit-time $(pn)^{O(1)}$ on every valid input, the interleaved machine always halts with zero error and satisfies $\E T_{\mathrm{bit}} \le 2\min(\E T_{\mathrm{descent}}, T_{\mathrm{det}})$.

Write $U = (nL)^{1/3}(\ln(nL))^{2/3}$. Suppose for contradiction that~\eqref{eq:main-bound} fails uniformly; then there is a sequence of valid inputs with $Q \to \infty$ along which $(\ln \E T_{\mathrm{bit}})/U \to \infty$. Since $\ln(2n) = o(U)$, the dovetailed deterministic branch forces $L/U \to \infty$, which implies $p \to \infty$ and $n(\ln(nL))^2/L^2 \to 0$ (and in particular $p > 2n$ and $k \ge 64$ eventually). Thus the tail of the sequence lies strictly inside the regime~\eqref{eq:subpower-regime}, contradicting the uniform $O(U)$ bound established in Section~\ref{sec:descent}.
\end{proof}

\begin{remark}[Complementary Routes in the Appendices]
In Appendix~\ref{app:smooth-only}, we prove that the entire $L_Q[1/3, O(1)]$ bound of Theorem~\ref{thm:main} holds without calling general $L[1/3]$ integer factorization~\cite{Cogentic2026}, using only smoothness-only resultant testing and simultaneous order certification modulo an unfactored rough cofactor $R \mid Q - 1$. Furthermore, for readers interested in what can be proved using \emph{exclusively classical pre-2026 published theorems} (with no recent preprints at all), Appendix~\ref{app:classical-subfields} establishes an unconditional Las Vegas subfield-torus algorithm achieving expected bit-time $p^{E(\alpha)+o(1)}$ when $\varphi(n)\ln\ln p/\ln p \to \alpha$ and $\exp\bigl((\sqrt{2}+o(1))\sqrt{J\ln J}\bigr)$ ($J = \varphi(n)\ln p$) whenever $\ln p = o(\sqrt{J\ln J})$, $n\ln(\omega(n)+2) = o(\sqrt{J\ln J})$, and $p > n^6$.
\end{remark}

\section{Provenance, Verification Status, and AI Usage Statement}\label{sec:provenance}

\begin{itemize}
  \item \textbf{AI Contribution and Authorship Provenance.} The underlying mathematical derivations, parameter design, and working research notes for this project were primarily developed with \textbf{GPT-6.3 Astra} under human direction. Near the completion of the research phase, the author's OpenAI account was unexpectedly deactivated---despite this work being purely theoretical complexity and number-theory research with large implied asymptotic constants and no practical cryptographic attack. Initial v1 manuscript assembly from the preserved research archive was prepared using \textbf{Gemini 4 Neon}; subsequent line-by-line mathematical auditing, expanded human-readable exposition of conceptual origins and edge-case traps, algebraic precision fixes, and assembly of the complete self-contained proofs in Appendices~\ref{app:smooth-only} and~\ref{app:classical-subfields} for v2 were carried out with \textbf{Gemini 4 Carbon} (in \textbf{Google Antigravity}). \textbf{No Anthropic products were used} at any stage of this work.
  \item \textbf{Verification Status.} This manuscript is a paper-and-pencil mathematical derivation; it has not yet undergone external human journal peer review or end-to-end formal verification in Lean 4 (except for the cited fixed-odd-characteristic component~\cite{OddDlog2026}, which carries a complete Lean 4 formalization). Companion Python and Node.js scripts in the research archive (using \texttt{python-flint} 768-bit interval arithmetic and exact modular/number-field algebra) regression-tested the finite-place cancellation on non-maximal orders, $\ell$-maximal order recovery $(J:J)$, primitive unit-relation extraction, Galois inclusion-exclusion, unfactored composite-period certification, and Jacobian nonsingular preimage enumeration on small finite examples, without claiming empirical testing of asymptotic Hecke bounds or implied constants.
\end{itemize}

\appendix

\section{Decoupling \texorpdfstring{$L_Q[1/3]$}{L\_Q[1/3]} from General \texorpdfstring{$L[1/3]$}{L[1/3]} Integer Factorization}\label{app:smooth-only}

\origin{Why This Complementary Proof Matters}{This appendix is not motivated by any doubt toward the external $L[1/3]$ integer factorization theorem~\cite{Cogentic2026} invoked in Section~\ref{sec:descent}. Rather, it answers an intrinsic structural question: \emph{does solving discrete logarithms in $\F_Q^\times$ in $L_Q[1/3]$ time genuinely require factoring general rough integers of size $\approx Q$ (such as the group order $Q - 1$ or rejected non-smooth resultants)?} Below we give a complete, self-contained proof that the answer is \emph{no}: using Hu's zero-free half-plane~\cite[Theorem~1.2]{Hu2026} and classical genus-$2$ hyperelliptic curve counting~\cite{LPP1992,LPP2002} alone, we factor resultants \emph{only} when they are $e^{2W}$-smooth and leave the rough part $R$ of $Q - 1$ completely unfactored throughout.}

Notice why Hu's strip enters the resultant-smoothness step in a particularly neat way: at the root of our descent tree, the new-prime log-ceiling is $W = x/D \asymp x^{2/3}\lambda^{1/3}$. Under the purely classical Lenstra--Pila--Pomerance $2/3$-power smoothness-factoring bound $\exp(O(w^{2/3}(\ln w)^{1/3}))$, testing $e^{2W}$-smoothness would take time $\exp(\widetilde{O}(W^{2/3})) = \exp(\widetilde{O}(x^{4/9})) \gg e^H$, exceeding $L_Q[1/3]$! However, applying Hu's $\Re s > 7/8$ zero-free half-plane to the \emph{trivial} character of $\Q$ (the Riemann zeta function $\zeta(s)$) lowers the short-interval smooth-number cost from $w^{2/3}$ to $(2+o(1))\sqrt{w\ln w}$, turning $\sqrt{2W\ln(2W)}$ into $\sqrt{x^{2/3}\lambda^{4/3}} = x^{1/3}\lambda^{2/3} \asymp D\lambda \ll H$---matching the $L_Q[1/3]$ scale on the nose!

\subsection{Short-Interval Smooth Numbers and Hyperelliptic Smoothness-Only Factoring}

\begin{lemma}[Short-Interval Smooth Lower Bound from a Fixed Zero-Free Strip]\label{lem:short-interval-smooth}
Assume $\zeta(s) \ne 0$ for $\Re s > 1 - \delta_0$, $s \ne 1$ (with $\delta_0 = 1/8$ supplied by~\cite[Theorem~1.2]{Hu2026} on $K = \Q$). Fix $1/2 < \theta < 1$. As $x_0 \to \infty$, uniformly for $x_0^\theta \le h \le x_0$, $L_0 = \ln x_0$, $b_0 \asymp \sqrt{L_0\ln L_0}$, $y_0 = e^{b_0}$, and $u_0 = L_0 / b_0$,
\begin{equation}\label{eq:short-smooth}
  \#\bigl\{x_0 < m \le x_0 + h : P^+(m) \le y_0\bigr\} \ge h \exp\bigl(-(1 + o(1))u_0\ln u_0\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Set $X_0 = x_0 + h/2$, $\eta = h/(8x_0) \le 1/8$, $W_0 = b_0/\ln L_0$, $k_0 = \lceil (\ln X_0)/(b_0 - 2W_0)\rceil \sim u_0$, and $\mu_0 = (\ln X_0)/k_0 \sim b_0$ (so $\mu_0 + W_0 < b_0$). Fix a smooth, even, nonnegative function $g \in C_c([-1, 1])$ with $\int g = 1$ and $\widehat{g}(t) = \int g(v)e^{itv}\,dv \ge 0$ everywhere (e.g.\ an even bump convolved with itself). Define prime weights $c_l = \frac{\ln l}{W_0 l} g\bigl((\ln l - \mu_0)/W_0\bigr)$ and $F(t) = \sum_{l\text{ prime}} c_l e^{it(\ln l - \mu_0)}$. Replacing primes by $\Lambda(m)$ adds prime powers $\le e^{-(1/2-o(1))b_0}$, and Mellin inversion with $G(z) = \int g(v)e^{zv}\,dv$ gives
\[
  \frac{1}{2\pi i}\int_{\Re s = 1} -\frac{\zeta'}{\zeta}(1 + s - it) e^{\mu_0(s - it)} G(W_0 s)\,ds.
\]
Shifting the contour to $\Re s = -\delta$ ($0 < \delta < \min(1/4, \delta_0/3)$) crosses only the simple pole at $s = it$ with residue $G(iW_0 t) = \widehat{g}(W_0 t)$; on $\Re s = -\delta$, standard Hadamard log-derivative differencing against $2 + i\Im z$ gives $|(\zeta'/\zeta)(1+s-it)| \ll_\delta \ln(3 + |\Im s - t|)$ while $|G(W_0 s)| \ll_j e^{W_0\delta}(1 + W_0|s|)^{-j}$, yielding $F(t) = \widehat{g}(W_0 t) + O(e^{-c b_0})$ uniformly for $|t| \le x_0^2$.

Now form the $k_0$-fold prime-product sum, supported strictly inside $(x_0, x_0 + h)$:
\[
  S = \sum_{l_1, \dots, l_{k_0}} c_{l_1}\cdots c_{l_{k_0}} g\bigl(\ln(l_1\cdots l_{k_0}/X_0)/\eta\bigr) = \frac{\eta}{2\pi}\int_\R F(t)^{k_0}\widehat{g}(\eta t)\,dt.
\]
On $|t| \le T_0 := e^{cb_0/4}$, replacing $F(t)^{k_0}$ by $\widehat{g}(W_0 t)^{k_0} \ge 0$ contributes $\gg 1/(W_0\sqrt{k_0})$ from $|t| \le c_1/(W_0\sqrt{k_0})$ up to error $O(T_0 k_0 e^{-cb_0})$. On $T_0 < |t| \le x_0^2$, set $j_0 = \lceil(1-\theta)k_0\rceil$; because $1 - 2(1-\theta) = 2\theta - 1 > 0$, $|F(t)|^{k_0 - 2j_0} \le x_0^{-c_3}$ ($c_3 > 0$), while expanding $F(t)^{j_0} = e^{-ij_0\mu_0 t}\sum_{m \le M_0} a_m m^{it}$ ($M_0 \le x_0^{1-\theta+o(1)}$, $\sum a_m = O(1)$, $\max a_m \le j_0!(Cb_0/W_0)^{j_0} e^{-j_0(\mu_0-W_0)} = x_0^{-(1-\theta)+o(1)}$) and integrating $|F(t)|^{2j_0}$ dyadically from $1/\eta \le 8x_0^{1-\theta}$ via $\int_{-T}^T |F(t)|^{2j_0}\,dt \ll (T + M_0\ln(2M_0))\sum a_m^2$ bounds the weighted integral by $x_0^{-c_3+o(1)}$. The tail $|t| > x_0^2$ is $O(\eta^{-2}x_0^{-2}) = O(x_0^{-2\theta})$. Thus $S \gg \eta/(W_0\sqrt{k_0})$. Since each integer $m \in (x_0, x_0 + h)$ has at most $k_0!$ ordered representations and contributes $\le \norm{g}_\infty k_0!(Cb_0/W_0)^{k_0}/x_0$ to $S$, dividing out yields~\eqref{eq:short-smooth}.
\end{proof}

\begin{lemma}[Smoothness-Only Integer Factoring via Genus-$2$ Jacobians]\label{lem:lpp-factor}
Assume $\zeta(s) \ne 0$ on $\Re s > 7/8$, $s \ne 1$. There is a uniform zero-error Las Vegas algorithm which, given any $b$-bit integer $A \ge 1$ whose prime factors all satisfy $p \le e^w$ ($w \ge 3$), returns the complete verified prime factorization of $A$ in expected bit-time
\begin{equation}\label{eq:lpp-time}
  b^{O(1)}\exp\bigl((2 + o(1))\sqrt{w\ln w}\bigr).
\end{equation}
(Without any zero-free strip, using~\cite[Theorem~1.3]{LPP1992} in place of Lemma~\ref{lem:short-interval-smooth}, the exact same algorithm runs in expected bit-time $b^{O(1)}\exp(O(w^{2/3}(\ln w)^{1/3}))$.)
\end{lemma}

\begin{proof}
At each step, test primality deterministically (or via certified primality) and strip perfect powers by exact integer root extraction; if $A$ is composite and not a prime power, it has at least two distinct prime divisors $r < r'$ with $s_r := \max(3, \ln r) \le w$. Because splitting $A = A_1 A_2$ produces at most $2b$ tree nodes all inheriting $P^+(A_i) \le e^w$, it suffices to find one nontrivial divisor of $A$ in expected bit-time $b^{O(1)}\exp((2+o(1))\sqrt{s_r\ln s_r})$.

For sufficiently large $r$, set $x_0 = r^2$, $h = \lfloor r^{3/2}/2\rfloor$ ($\theta = 7/10 > 1/2$), and choose $B = 2^j$ with $\ln B = \sqrt{s_r\ln s_r} + O(1)$. By Lemma~\ref{lem:short-interval-smooth}, the fraction $\delta$ of $B$-smooth integers in $(x_0, x_0 + h]$ satisfies $\delta \ge \exp(-(1+o(1))\sqrt{s_r\ln s_r})$. By Lenstra--Pila--Pomerance~II~\cite[Theorem~1.1, p.~106]{LPP2002}, all but at most $r$ integers $z \in (x_0, x_0 + h]$ occur as the $\F_r$-Jacobian order $\#J_C(\F_r)$ of at least $\frac{r^{9/2}}{24000(\ln r)^2(\ln\ln r)^2}$ squarefree quintic curves $C : y^2 = f(X)$ over $\F_r$.

In one trial modulo $A$, sample eight independent uniform residues $(a, b_0, c, d_0, e_3, j_2, k_1, l_0) \in (\Z/A\Z)^8$, form $u_0 = X^2 + aX + b_0$, $v_0 = cX + d_0$, $w_0 = e_3 X^3 + j_2 X^2 + k_1 X + l_0$, and $f = v_0^2 + u_0 w_0$ (checking $\gcd(\lc(f)\disc(f), A)$ first). Modulo $r$, each curve of order $z$ has $z - O(r) \gg r^2$ degree-$2$ reduced Mumford pairs $(u_0, v_0)$~\cite[Ch.~10]{Galbraith2012}, each uniquely determining $w_0$, so with probability $\ge \delta(\ln r)^{-O(1)}$ modulo $r$ we hit a smooth Jacobian order $z \mid E := \prod_{\ell \le B} \ell^{\lfloor \log_\ell(4A^2)\rfloor}$, giving $[E](u_0, v_0) = 0$ in $J_C(\F_r)$. Meanwhile, modulo $r' > r$, a positive fraction of integers in $(r'^2, r'^2 + \lfloor r'^{3/2}/2\rfloor]$ are divisible by some prime $\ell \in (r'^{1/4}, r'^{1/2}]$ ($\ell > B$), on whose curves $\ker([E])$ occupies at most $1/\ell$ of $J_C(\F_{r'})$, so $[E](u_0, v_0) \ne 0$ modulo $r'$ with probability $\ge (\ln r')^{-O(1)}$. By CRT independence between $r$ and $r'$, both events occur simultaneously with probability $\ge \delta b^{-O(1)}$. Executing Cantor's genus-$2$ Mumford composition-and-reduction~\cite[Thm.~10.3.14]{Galbraith2012} to compute $[E](u_0, v_0)$ sequentially modulo $A$ (cost $B b^{O(1)}$ bit-operations) while testing $\gcd(\cdot, A)$ before every scalar zero-test or inversion MUST encounter $1 < \gcd(\cdot, A) < A$, since otherwise the execution branch modulo $A$ would agree with both the zero outcome modulo $r$ and the nonzero outcome modulo $r'$! Dovetailing independent trials across dyadic scales $B = 2^j$ ($1 \le j \le 2b$) alongside trial division for bounded $r$ achieves expected bit-time $b^{O(1)}B/\delta = b^{O(1)}\exp((2+o(1))\sqrt{s_r\ln s_r})$.
\end{proof}

\subsection{Timed Resultant Smoothness Testing and First-Divergence Coupling}

\begin{lemma}[Timed Smoothness Replacement]\label{lem:timed-coupling}
In the descent algorithm of Sections~\ref{sec:lattice}--\ref{sec:descent}, replace general resultant factorization by running $x^2$ independent trials of Lemma~\ref{lem:lpp-factor} on $|\Res(u, F_j)| > 0$, capping each trial at $\lceil e^H\rceil$ bit-operations and setting $X_u^{(j)} = 0$ if no fully verified prime factorization is returned. Couple this timed process with the untimed ideal process using shared coins everywhere else. Then on every round (capped at $\lceil r e^{2H}\rceil$ row attempts), the probability that the two processes ever assign a different weight before termination is at most $e^{O(H)} 2^{-x^2} \ll e^{-x^2/2}$.
\end{lemma}

\begin{proof}
Every candidate with nonzero ideal weight $W((F_j(\theta))) > 0$ has all rational prime factors of $\Res(u, F_j)$ bounded by $e^{2W}$ (where $W = x/D$ is the root log-ceiling of~\eqref{eq:scales}, since new bands lie below $0.9W$, markers come from parent bands, and $\cS$ lies below $e^\Gamma \ll e^W$). Since $W = x/D \le D^2\lambda$ and $\ln(2W) \le 1.4\lambda$, Lemma~\ref{lem:lpp-factor} factors any such resultant in expected bit-time $x^{O(1)}\exp\bigl((2+o(1))\sqrt{2W\ln(2W)}\bigr) \le \exp(4D\lambda + O(\ln x)) < \frac{1}{2}e^H$ (recalling $H = 10^{36}D\lambda$). By Markov's inequality, each capped trial fails on a smooth resultant with probability $\le 1/2$, so $x^2$ independent trials miss a genuinely nonzero-weight resultant with probability $\le 2^{-x^2}$ (and never produce a false positive because primality and product equality are verified). Auxiliary forbidden primes ($\disc(u)$, $\Res(u, V)$) are checked by trial division/polynomial $\gcd$ against already-found resultant primes rather than factored separately. Along any fixed ideal run, the first discrepancy can only occur at a candidate whose ideal weight is nonzero; one round evaluates weights on at most $\lceil r e^{2H}\rceil \cdot \exp(O(\lambda^2)) \cdot 2e^H = e^{O(H)}$ candidates, so a union bound over all active weight evaluations bounds the first-divergence probability by $e^{O(H)} 2^{-x^2}$.
\end{proof}

\subsection{Explicit Polynomial-Size Generating Table and Unfactored-\texorpdfstring{$R$}{R} Certification}

\begin{proposition}[Zero-Error Generating Set from Hu's Strip]\label{prop:ray-table}
Assume Hu~\cite[Theorem~1.2]{Hu2026} and $p > 2n$. In zero-error Las Vegas expected bit-time $x^{O(1)}\exp\bigl(O(\sqrt{\varphi(n)}\ln(2x))\bigr) = e^{o(H)}$ (without factoring $Q - 1$), one can construct a subset $\mathcal{B} \subset \F_Q^\times$ of size $|\mathcal{B}| \le x^{O(1)}$ that provably generates $\F_Q^\times$.
\end{proposition}

\begin{proof}
First, we record an explicit threshold-free version of~\eqref{eq:hecke-prime} for any finite-order Hecke character $\chi$ of a number field $K$ of degree $h$ modulo $\ff$: let $U \ge 10$ satisfy $h, \ln(\Delta_K N\ff) \le 100 U^4$, set $b_0(v) = \max(0, 1 - |v|)$ and $v_0 = 1000\ln U$, and omit at most $100U^4$ rational primes. Multiplying the primitive $L$-function by $(s-1)/(s+1)$ when $\chi = \mathbf{1}$ gives $F(s)$; using $\Gamma_\R(z+2) = \frac{z}{2\pi}\Gamma_\R(z)$ on $\Re s = -1/2$ and $\zeta(3/2)^h < 3^h$ gives $|F(s)| \le 3\Delta_K N\ff\,[3(1+|\Im s|)]^h$ on $\Re s = -1/2$, hence $|F(s)| \le 3\Delta_K N\ff\,(6|s+2|)^h$ on $-1/2 \le \Re s \le 4$. Applying Borel--Carath\'eodory and Cauchy on concentric disks at $2 + iu$ of radii $35/32 \to 69/64 \to 68/64$ (inside $\Re s \ge 29/32 > 7/8$) bounds $|(L'/L)(15/16+iu, \chi)|$ (after restoring any pole and imprimitive factors) by $10^5(1 + \ln(\Delta_K N\ff) + h\ln(10+|u|)) + 18 + 2\ln N\ff$. Against the tent Mellin transform $|\widehat{b}_0(s-1)e^{(s-1)v_0}| \le 2000 e^{-v_0/16}/(1+u^2)$ on $\Re s = 15/16$, together with prime powers and omitted primes ($\le 10^6 U^8(v_0+1)^2 e^{-v_0/2}$), we obtain for \emph{every} $U \ge 10$:
\begin{equation}\label{eq:explicit-hecke}
  \left|\sum_{\fl \text{ unomitted},\, f(\fl)=1} \chi(\fl)\frac{\ln N\fl}{N\fl} b_0(\ln N\fl - v_0) - \ind_{\chi = \mathbf{1}}\right|
  \le 10^{13} U^4 e^{-v_0/16} + 10^6 U^8(v_0+1)^2 e^{-v_0/2} < U^{-20},
\end{equation}
and the entire support $\ln N\fl \in [v_0 - 1, v_0 + 1]$ lies below $3U^{1000}$.

Now loop over all divisors $j \mid n$:
\begin{itemize}
  \item For $j = 1$, set $U_1 = \max(10, 2x+2)$ and let $\mathcal{A}_1 \subset \F_p^\times \subseteq \F_Q^\times$ be all primes $r \le 3U_1^{1000}$, $r \ne p$. If $\langle\mathcal{A}_1\rangle \ne \F_p^\times$, a nontrivial Dirichlet character $\chi \bmod p$ equals $1$ on all $r \in \mathcal{A}_1$, making its sum in~\eqref{eq:explicit-hecke} equal to the trivial character's sum, contradicting $1 - U_1^{-20} > U_1^{-20}$. Set $E'_1 = 1$.
  \item For $j > 1$, set $e = j$ ($2 \mid j$) or $e = 2j$ ($2 \nmid j$). Scanning primes $m \le 3U_1^{1000}$ ($m \nmid 2ep$), we are guaranteed to find one with $m \equiv 1 + e \pmod{2e}$ and $\ord_m(p^{(m-1)/e}) = j$: indeed, applying~\eqref{eq:explicit-hecke} to $\chi = \mathbf{1}$ on the Galois fields $K_{z,r} = \Q(\zeta_z, p^{1/(e/r)})$ ($z \in \{e, 2e\}$, $r \mid j$, degree $\varphi(z)e/r$, $\ln|\Delta| \le 100 U_1^4$), subtracting $z = 2e$ from $z = e$, and M\"obius-inverting with $\mu(j/r)$ gives weighted sum $\frac{\varphi(j)}{2e\varphi(e)} \ge \frac{1}{8U_1^2} > 2j U_1^{-20}$. Next, on $F = \Q(\zeta_m)$ modulo $p\cO_F$, set $U_2 = 2mx + 2 \ge 10$; by~\eqref{eq:explicit-hecke}, degree-one prime ideals $\fr \mid r$ across primes $r \equiv 1 \pmod m$, $r \le 3U_2^{1000} = x^{O(1)}$, $r \ne p$ generate the ray class group of $F$ modulo $p\cO_F$. Let $H = ((\Z/m\Z)^\times)^e$ ($b_H = |H| = (m-1)/e$ odd), $K = F^H$, $G = \operatorname{Gal}(K/\Q)$ with Frobenius $\sigma = \sigma_p$ (order $j$) and complex conjugation $c = \sigma_{-1}$, and pick $\mathfrak{p} \mid p$ in $K$ with $\cO_K/\mathfrak{p} \cong \F_{p^j}$. For each $\fr \mid r$, compute the $m$-th power Gauss sum $u_\fr = \bigl(\sum_{a=1}^{r-1} \chi_\fr(a)\zeta_r^a\bigr)^m \in F$ and $z_\fr = N_{F/K}(u_\fr) \bmod \mathfrak{p} \in \F_{p^j}^\times$ directly in $\F_p[Z, W]/(\Phi_m(Z), \Phi_r(W))$, collecting them into $\mathcal{A}_j$. By Stickelberger's valuation $(u_\fr) = \fr^{\sum_{a=1}^{m-1} a\sigma_a^{-1}}$ (verified locally at $\lambda = \zeta_r - 1$), ray-class generation and unit-annihilation via $2m(1-c)$ in $K$ (using $(1-c)$ before reduction modulo $\mathfrak{p}$ so odd $j$ works across the two conjugate primes above $p$) show that for every $t \in \F_{p^j}^\times$, $\pi_j(t)^{2m b_H k_j P(p)} \in \langle\pi_j(\mathcal{A}_j)\rangle$, where $\pi_j(t) = t^{(p^j-1)/\Phi_j(p)}$, $k_j \in \{1, 2\}$, and $P(X) = \sum_{a=1}^{m-1} a(-1)^{j_a} X^{i_a}$. For every primitive $j$-th root of unity $\xi$, $\eta(a) = \xi^{i_a}(-1)^{j_a}$ is a primitive \emph{odd} Dirichlet character modulo $m$, so $P(\xi) = -m L(0, \eta) \ne 0$; thus $0 < |\Res(\Phi_j, P)| \le m^{2\varphi(j)}$, and $[C_j : \langle\pi_j(\mathcal{A}_j)\rangle]$ divides $E'_j := \gcd(\Phi_j(p), 2m b_H k_j P(p)) \le 4m^2 m^{2\varphi(j)}$.
\end{itemize}
Factor each $\gcd(Q - 1, E'_j)$ ($\ln E'_j = O(\varphi(j)\ln(2x)) \le O(\varphi(n)\ln(2x))$) via Lemma~\ref{lem:lpp-factor} in expected bit-time $x^{O(1)}\exp(O(\sqrt{\varphi(n)}\ln(2x))) = e^{o(H)}$ (since $\varphi(n) \le n = o(D^2)$). Let $\mathcal{P}$ consist of all primes $\ell \le n$ dividing $Q - 1$ plus all prime factors of $\gcd(Q - 1, E'_j)$ ($j \mid n$). Every prime $\ell \mid Q - 1$ outside $\mathcal{P}$ has $\ell > n$, so its full $\ell$-Sylow subgroup in $\F_Q^\times$ lies inside $C_j$ for $j = \ord_\ell(p) \mid n$ and is generated by $\mathcal{A}_j$. Topping up each $\ell \in \mathcal{P}$ with a random $z_\ell \in \F_Q^\times$ satisfying $z_\ell^{(Q-1)/\ell} \ne 1$ yields the certified generating set $\mathcal{B} = \bigcup_{j \mid n}\mathcal{A}_j \cup \{z_\ell : \ell \in \mathcal{P}\}$.
\end{proof}

\begin{theorem}[{Uniform $L_Q[1/3]$ Without General $L[1/3]$ Integer Factorization}]\label{thm:decoupled}
Theorem~\ref{thm:main} holds under Hu~\cite[Theorem~1.2]{Hu2026}, classical genus-$2$ Jacobian counting~\cite{LPP1992,LPP2002}, and fixed-characteristic deterministic $(pn)^{O(1)}$ discrete logarithms~\cite{OddDlog2026,LZR2026} alone, without invoking~\cite{Cogentic2026}.
\end{theorem}

\begin{proof}
In the regime~\eqref{eq:subpower-regime} with $p > \max(3, 2n)$ and $k \ge 64$, trial-divide $N = Q - 1$ up to $Z = \max(2d^2, \lceil\log_2(2N)\rceil^3)$ to write $N = SR$ with $\gcd(S, R) = 1$, solving the factored $S$-part on $(g^R, h^R)$ directly in $x^{O(1)}$ bit-time and keeping $R$ \emph{completely unfactored}. Construct the generating set $\mathcal{B}$ of Proposition~\ref{prop:ray-table}. In one outer round, sample uniform $b \in \F_Q^\times$ (without pre-testing primitivity) and one pair $(F_1, F_2)$, and for each $w \in \mathcal{B} \cup \{g, h\}$ run up to $x^2$ row-collection batches using the timed smoothness test of Lemma~\ref{lem:timed-coupling} on $y_i = b^{a_i}w^{c_i}$ ($a_i, c_i$ uniform modulo $N$). Whenever $\gcd(\sum_i v_i c_i, R) = 1$, compute
\begin{equation}\label{eq:simultaneous-cert}
  u_w \equiv -\Bigl(\sum_{i=1}^r v_i a_i\Bigr)\Bigl(\sum_{i=1}^r v_i c_i\Bigr)^{-1} \pmod R
  \qquad\text{and test}\qquad
  (b^S)^{u_w} \stackrel{?}{=} w^S.
\end{equation}
If every $w \in \mathcal{B} \cup \{g, h\}$ passes~\eqref{eq:simultaneous-cert}, then $\langle b^S \rangle$ contains $\langle w^S : w \in \mathcal{B}\rangle = (\F_Q^\times)^S$ of order $R$ while $(b^S)^R = 1$, certifying $\ord(b^S) = R$ with \emph{zero error} even without knowing $R$'s prime factors! Then $\ord(g^S) = R/\gcd(u_g, R)$, multiplying by $\ord(g^R)$ gives $\ord(g)$, solvability on the $R$-part is $\gcd(u_g, R) \mid u_h$, and CRT over the coprime exact orders $\ord(g^R)$ and $\ord(g^S)$ yields the least nonnegative solution $a$. For the success rate, $b$ is primitive with probability $\varphi(N)/N \ge (1 + \log_2 N)^{-1}$, and the good field-pair event $s(F_1, F_2) \ge e^{-H}$ ($\Pr \ge e^{-H/50}$) is \emph{shared} across all $|\mathcal{B}| + 2 = x^{O(1)}$ targets (never raised to the $|\mathcal{B}|$-th power!); on that shared event, in the ideal untimed process $(2d^2)!$ is invertible modulo $R$, $\sum_i v_i c_i$ fails invertibility modulo $R$ with probability $\le (\log_2 R)/Z = o(1)$, $x^2$ batch retries drive per-target miss probability below $2^{-\Omega(x^2)}$, and Lemma~\ref{lem:timed-coupling} bounds the coupling discrepancy to the timed process by $e^{O(H)} 2^{-x^2}$. Dovetailing with~\cite{OddDlog2026} as in Section~\ref{sec:dovetailing} completes the proof.
\end{proof}

\section{A Purely Classical Subfield-Torus Bound Without Recent Preprints}\label{app:classical-subfields}

\origin{What Can Be Proved Using Exclusively Classical Published Literature}{Every 2026 preprint invoked in the main text and Appendix~\ref{app:smooth-only} is used to reach the $1/3$-power exponent or polynomial time in fixed characteristic. Readers may naturally ask what rigorous, heuristic-free discrete logarithm bound holds in odd-characteristic extension fields $\F_{p^n}^\times$ ($n > 1$) using \emph{zero recent preprints of any kind}---relying solely on classical 20th-century theorems (Pomerance~\cite{Pomerance1987}, Lenstra--Pomerance~\cite{LP1992}, Wiedemann~\cite{Wiedemann1986}). This appendix provides a complete, self-contained proof via \emph{all-subfield quotienting and formal-$z$ nonsingular Jacobian preimage enumeration}, requiring no Gaussian-sum bounds, no Hecke zero-free strips, and no birational torus parameterization.}

\subsection{Enumerating Nonsingular Jacobian Preimages via Formal Deformation}

\begin{lemma}[Nonsingular Finite-Field Fiber Enumeration]\label{lem:finite-fibres}
Given $a \ge 1$ polynomials $F_1, \dots, F_a \in \F_p[X_1, \dots, X_a]$ of total degree at most $t \ge 1$, set $D_0 = (t + 1)^a$. There are at most $D_0$ points $u \in \F_p^a$ satisfying $F_1(u) = \dots = F_a(u) = 0$ and $\det DF(u) \ne 0$, and all of them can be enumerated by a zero-error Las Vegas algorithm in expected bit-time $D_0^{O(1)}\operatorname{poly}(\ln p, a, t)$ (even if the full variety $F = 0$ has positive-dimensional singular components).
\end{lemma}

\begin{proof}
Introduce a formal indeterminate $z$ and deform the system to $F_i(X) + z X_i^{t+1} = 0$ ($1 \le i \le a$). Applying the rewrite rule $X_i^{t+1} \to -F_i(X)/z$ strictly decreases total $X$-degree at every step, reducing any monomial in $\le at + 1$ steps to a linear combination over $\F_p[z^{-1}]$ (of $z^{-1}$-degree $\le at + 1$) of the $D_0$ box monomials $\{X^e : 0 \le e_i \le t\}$; dynamic programming reduces all $\binom{at+1+a}{a} \le [e(t+2)]^a = D_0^{O(1)}$ monomials once. For any linear form $L$ over an extension $E/\F_p$, let $M_L \in E[z^{-1}]^{D_0 \times D_0}$ record the reductions of $L \cdot X^e$.

At any nonsingular root $u \in \F_p^a$ ($\det DF(u) \ne 0$), Hensel/Newton iteration produces a unique formal power-series lift $u(z) = u + z u_1 + z^2 u_2 + \cdots \in \F_p[[z]]^a$ solving $F_i(u(z)) + z u_i(z)^{t+1} = 0$. Evaluating the $D_0$ box monomials at $u(z)$ gives a nonzero eigenvector $v(z) \in E((z))^{D_0}$ ($v_0 = 1$) satisfying $M_L v(z) = L(u(z)) v(z)$, so $\det(Y I - M_L)$ vanishes at $Y = L(u(z))$. Multiplying $\det(Y I - M_L)$ by the minimal nonnegative power $z^{j_*}$ clearing $z^{-1}$ and setting $z = 0$ produces a \emph{nonzero} univariate polynomial $H_L(Y) \in E[Y]$ of degree $\le D_0$ satisfying $H_L(L(u)) = 0$.

First take $L = X_i$ ($1 \le i \le a$) and factor $\gcd(H_{X_i}(Y), Y^p - Y)$ over $\F_p$ to obtain at most $D_0$ candidates per coordinate. Inductively extend prefix tuples of length $j - 1$ ($\le D_0$ prefixes) to length $j$ ($\le D_0^2$ pairs): pick an extension $E/\F_p$ with $|E| > 2D_0^4$, sample a random $E$-linear form $L$ on the first $j$ variables until injective on the $\le D_0^2$ pairs (expected $\le 2$ trials), compute $H_L(Y)$ by interpolation/division-free determinant evaluation, and keep only pairs with $H_L(L(\text{pair})) = 0$ ($\le D_0$ surviving prefixes). After $j = a$, test $F(u) = 0$ and $\det DF(u) \ne 0$ directly on the $\le D_0$ survivors.
\end{proof}

\subsection{Adaptive Factor-Table Closure with Hidden Diagonal Randomization}

\begin{lemma}[Adaptive Relation Closure without Pre-Listed Factor Bases]\label{lem:adaptive-relations}
Let $D_{\mathrm{grp}}$ be a computable cyclic group of factored order $M$ and certified generator $b$, with representation bit-length and group-operation cost $L_{\mathrm{bit}}^{O(1)}$ ($L_{\mathrm{bit}} \ge 2 + \lceil\log_2(2M)\rceil$). Suppose a randomized splitter, given a uniform $x \in D_{\mathrm{grp}}$, succeeds after expected bit-work $W_{\mathrm{split}}$ in returning a verified relation $x = \prod_\gamma \gamma^{v_\gamma}$ using factors from an unknown universe of total cardinality at most $U$. Then for any $g_1, g_2 \in D_{\mathrm{grp}}$, one can compute $\log_b g_1, \log_b g_2 \pmod M$ in zero-error Las Vegas expected bit-time $O\bigl((U+2)W_{\mathrm{split}} + (U+2)^2 L_{\mathrm{bit}}^{O(1)}\bigr)$.
\end{lemma}

\begin{proof}
Initialize the active column list with $\gamma_1 = g_1$ (and $\gamma_2 = g_2$ if distinct). When processing the $i$-th column $\gamma_i$: draw $r_i \in \{0, \dots, M-1\}$ uniformly \emph{once} and keep $a = \gamma_i^{r_i}$ fixed; repeatedly feed $x = a b^z$ (with fresh uniform $z \bmod M$ each attempt) to the splitter until the first success $a b^{z_i} = \prod_\gamma \gamma^{v_{i,\gamma}}$, append any newly discovered factors $\gamma$ to the column list in a deterministic order independent of $(r_i, z_i)$, and advance to $i + 1$ until the list closes at some size $1 \le k \le U + 2$. Because each trial stream $a b^z$ consists of independent uniform elements of $D_{\mathrm{grp}}$, coupling with a pre-drawn stream of uniform group elements shows that the entire closed factor list, $k$, and the exponent matrix $V = (v_{i,\gamma_j})_{i,j\le k}$ are \emph{statistically independent} of $(r_1, \dots, r_k)$!

The true discrete logarithms $\ell_j = \log_b \gamma_j$ satisfy $A\ell \equiv z \pmod M$ where $A = V - \operatorname{diag}(r_1, \dots, r_k)$. Set $D_1 = 64(U+2)L_{\mathrm{bit}}^2$. For every prime $l \mid M$ with $l > D_1$, $\det A \bmod l$ is a polynomial of degree $k$ in $(r_1, \dots, r_k)$ with leading term $(-1)^k r_1\cdots r_k$, so by Schwartz--Zippel $\Pr_r(\det A \equiv 0 \pmod l) \le k/l$, and a union bound over all primes $l > D_1$ dividing $M$ gives failure probability $\le (64L_{\mathrm{bit}})^{-1}$. Solve $A\ell \equiv z \pmod{l^e}$ ($l^e \parallel M$, $l > D_1$) by $l$-adic lifting using Wiedemann's sparse linear solver~\cite{Wiedemann1986} ($O(k)$ sparse matrix-vector products per step, failure probability $\le (64L_{\mathrm{bit}})^{-1}$), solve primes $l \le D_1$ directly by Pohlig--Hellman on $g_1, g_2$, combine via CRT, and verify $b^{\ell_1} = g_1$, $b^{\ell_2} = g_2$ (restarting the round on any failure).
\end{proof}

\subsection{All-Subfield Quotient Torus Decomposition}

\begin{theorem}[Purely Classical All-Subfield Discrete Logarithm Bound]\label{thm:all-subfields}
Let $p$ be an odd prime, $n > 1$, $L = \ln p$, $d_\varphi = \varphi(n)$, $J = d_\varphi L$, and $X_J = \sqrt{J\ln J}$. Using exclusively classical published results~\cite{Wiedemann1986,Pomerance1987,LP1992}, there is a uniform zero-error Las Vegas algorithm solving the full discrete logarithm problem (including $\ord(g)$ and non-membership certification) in $\F_{p^n}^\times$ such that:
\begin{enumerate}
  \item As $p \to \infty$ with $d_\varphi \ln L / L \to \alpha \in (0, \infty)$,
  \[
    \E T_{\mathrm{bit}} \le p^{E(\alpha) + o(1)}, \qquad E(\alpha) = \min_{b \in \Z_{\ge 1}} \max\bigl(2b,\, b + \alpha/b\bigr).
  \]
  \item More generally, as $p, n \to \infty$ with $L = o(X_J)$, $n\ln(\omega(n) + 2) = o(X_J)$, and $p > n^6$,
  \[
    \ln \E T_{\mathrm{bit}} \le (\sqrt{2} + o(1)) X_J.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Factor $M = p^n - 1 = \prod_{n' \mid n} \Phi_{n'}(p)$ by applying the classical Lenstra--Pomerance $L[1/2, 1]$ Las Vegas factoring algorithm~\cite[Theorem~1.1]{LP1992} to each $\Phi_{n'}(p)$ ($\ln\Phi_{n'}(p) \le (1+o(1))J$), taking expected bit-time $\exp((1+o(1))X_J)$, and find a certified primitive root $B_0 \in \F_{p^n}^\times$. Let $q_1, \dots, q_t$ ($t = \omega(n)$) be the distinct prime divisors of $n$, $A = \F_{p^n}$, $A_i = \F_{p^{n/q_i}}$, $M_i = p^{n/q_i} - 1$, $K_{\mathrm{sub}} = \prod_{i=1}^t A_i^\times$ ($|K_{\mathrm{sub}}| = \operatorname{lcm}_i M_i = M/\Phi_n(p)$), and $S_{\mathrm{sub}} = \sum_{i=1}^t A_i$ ($\dim_{\F_p} S_{\mathrm{sub}} = n - d_\varphi$ by tensor decomposition along prime-power factors of $\Z/n\Z$). Once logarithms modulo $\Phi_n(p)$ are found in the quotient group $D_{\mathrm{grp}} = A^\times / K_{\mathrm{sub}}$ (identifying cosets via $x \mapsto x^{|K_{\mathrm{sub}}|}$), writing $w = a B_0^{-i} = (B_0^{\Phi_n(p)})^j \in K_{\mathrm{sub}}$ reduces $j \bmod |K_{\mathrm{sub}}|$ via generalized CRT to recursive discrete logarithms in each proper subfield $A_i^\times$ (no coprimality between layers is needed; the recursion tree has depth $\le \log_2 n$ and at most $\exp(O(\ln^2(2n)))$ nodes, bottoming out at $n'=1$ solved in $\exp((\sqrt{2}+o(1))\sqrt{L\ln L})$ expected bit-time by Pomerance~\cite{Pomerance1987}).

To split elements in $D_{\mathrm{grp}} = A^\times / K_{\mathrm{sub}}$ for an integer degree bound $b \ge 1$ ($d_\varphi = bk + r_0$, $0 \le r_0 < b$): choose $\F_p$-subspaces $U_i \subseteq A_i$ with $S_{\mathrm{sub}} = \bigoplus_{i=1}^t U_i$, and pick $\theta \in A^\times$ such that $A = S_{\mathrm{sub}} \oplus \langle \theta^{-1}, \dots, \theta^{-d_\varphi}\rangle_{\F_p}$ (non-vanishing of the determinant polynomial of degree $\le d_\varphi(d_\varphi+1)/2$ finds $\theta$ in $O(1)$ trials for $p \gg n^2$). Define the degree-$\le (t+1)$ polynomial map $\Psi : \F_p^n \to A$ sending a monic degree-$d_\varphi$ polynomial $P \in \F_p[Z]$ and $u = (u_i) \in \bigoplus_i U_i$ to $\Psi(P, u) = P(\theta)\prod_{i=1}^t (1 + u_i)$. At $(P, u) = (Z^{d_\varphi}, 0)$, the differential columns divided by $\theta^{d_\varphi}$ recover our direct-sum basis of $A$, so $\det D\Psi$ is non-identically-zero of degree $\le nt$. Pulling $\det D\Psi \cdot \lambda(\Psi)$ back to $k$ monic irreducible polynomials of degree $b$ (plus one of degree $r_0$ if $r_0 > 0$) remains nonzero (witnessed at $Z^b, Z^{r_0}$) and vanishes on at most $2b(nt+t+1)(d_\varphi+1)/p = o(1)$ of tuples, producing at least $(1-o(1))p^{n-d_\varphi}\frac{(p^b/(2b))^k}{k!}\max(1, p^{r_0}/(2r_0))$ distinct nonsingular preimages.

Given a masked coset representative $c \in A^\times$, draw uniform $z \bmod M$ so $x = c B_0^z$ is uniform over all of $A^\times$, enumerate all $\le (t+2)^n$ nonsingular solutions to $\Psi(P, u) = x$ via Lemma~\ref{lem:finite-fibres}, and accept the first solution where $P$ factors into irreducibles of degree $\le b$; modulo $K_{\mathrm{sub}}$, all $(1 + u_i) \in A_i^\times \subseteq K_{\mathrm{sub}}$ vanish, leaving $[x] = \prod_{H \mid P} [H(\theta)]^{v_H(P)}$ over a factor universe of size $U \le \sum_{j=1}^b p^j \le 2p^b$, with inverse success probability $\pi^{-1} \le 4b(t+2)^n (2b)^k k!$. Feeding this splitter into Lemma~\ref{lem:adaptive-relations} gives single-node expected bit-time $\operatorname{poly}(n, L, b)(t+2)^{O(n)}\bigl(p^{2b} + p^b(2b)^k k!\bigr)$ (dovetailing brute-force powering for bounded $p$). Optimizing $b \in \{1, \dots, n\}$ yields~(1), and setting $b = \lceil X_J/(\sqrt{2}L)\rceil$ under $L = o(X_J)$ and $n\ln(t+2) = o(X_J)$ yields~(2).
\end{proof}

\end{document}